\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Distortion of unions of two subsets of Lebesgue spaces}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Two subsets of a metric space each embed isometrically into
$\ell_q$. Must their union embed with bounded distortion?
Among finite exponents $q\ge1$, only $q=2$ admits such a
bound. We prove the negative direction even with $L_q$ as
target, answering a question of Makarychev and Makarychev.
For each fixed $q\ne2$ we also give a countable counterexample.

Below two we compare two lists of signs of Gaussian projections.
We price the crossings between lists by comparing their Hamming
distances after taking powers. At $q=1$ our examples on at most
$M$ points require distortion of order
$\sqrt{\log M}/\log\log M$. For $1\le q\le2$ varying with $M$,
the worst distortion stays bounded exactly when
$(2-q)\log\log M$ stays bounded.

Above two we match two tori and test their derivatives on
Gaussian polynomials. For each fixed $2<q<\infty$ the logarithm
of the worst distortion has order $\log\log M$. The same
holds for the logarithm of the worst Lipschitz extension
constant for $\ell_q$-valued maps on $M$-point domains in $\ell_q$.
When $q\ge2$ and $(q-2)\log\log M\to t<\infty$, this
extension constant tends to $e^{t/4}$.
For $2\le q\le3$ the logarithm of the worst distortion lies
between constant multiples of $1+(q-2)^2\log\log M$ and
$1+(q-2)\log\log M$. In our construction, saving the second
factor of $q-2$ by matching phase averages would force the
two lists to agree up to sign on almost all their mass.

For sources of Markov type two, harmonic extension and convex
separation give a loss at most $M_2(X)(C\log(2\lambda))^{1/2-1/q}$
into $L_q$ for all $q\ge2$ finite, where $\lambda$ bounds the
doubling constant of the image. The image may be infinite.
The exponent is sharp for harmonic extension in energy.

Gluing two finite-dimensional $\ell_q$ spaces along a linear
subspace has bounded distortion except at even integers above
two. Allowing one norm to change by any fixed factor above
one leaves only the Hilbert exponent. For $1\le q<2$ the
worst distortion of these gluings in dimension $N$ has order
$N^{1/q-1/2}$. Above two, even nonlinear changes of both
ambient copies with growing distortion can leave the two
restrictions as far apart in Lipschitz norm as disjoint supports.

\end{abstract}

\section{When a crossing creates a shortcut}

If two parts of a metric space each fit isometrically in
$\ell_q$, for which finite $q\ge1$ must the union embed
with bounded distortion? The answer is exactly two.
The Hilbert case is due to Makarychev and Makarychev~\cite[Theorem~1.1]{mm}.
We prove the converse, including the case of two disjoint pieces.

Suppose two lists of labels describe the same objects. Give
each list its own distance and join labels of the same object
by an edge of length $B$. To preserve the first list exactly,
an excursion through the second list must never save length.
For two objects the test is
\[
 \begin{array}{ccc}
 a&\xrightarrow{\qquad d_1\qquad}&a'\\
 {\scriptstyle B}\downarrow&&\downarrow{\scriptstyle B}\\
 b&\xrightarrow{\qquad d_2\qquad}&b'
 \end{array}
 \qquad |d_1-d_2|\le 2B.
\]
Checking both directions for every pair suffices. Shorten
each excursion in turn. The question is how small we can make
$B$ while forcing the two representations to be incompatible
in one target space.

A map has distortion at most \(D\) if after one rescaling every distance is multiplied by a number in \([1,D]\). Write \(c_q\) for the infimum of the distortions into real \(L_q\). We distinguish \(L_q\) on arbitrary measure spaces from the sequence space \(\ell_q\).

\begin{statementblock}{Theorem}{union}{Two isometric pieces}

Fix \(1\le q<2\) and put \(p=1/q\). For all sufficiently large \(M\) there is a metric space on at most \(M\) points that is the disjoint union of two subsets isometric to subsets of \(\ell_q\), yet has

\[             c_q\gtrsim_q
             \left(\frac{k^{2p-1}}{\log k}\right)^{1/(2(3-2p))},
             \quad k=\left\lfloor c\frac{\log M}{\log\log M}\right\rfloor .\]

In particular the bound at \(q=1\) is of order \(\sqrt{\log M}/\log\log M\). For each such \(q\) there is also a countable space with the same two-piece property and no bi-Lipschitz embedding into \(L_q\).

\prooflink{union}{Proof}\end{statementblock}

In the estimate $c>0$ is an absolute constant. Section~\ref{sec:3}
removes the dependence on $q$ from the implicit factor and
the starting size. The order at $q=1$ refers to the constructed
spaces. We do not claim a matching general upper bound.

Above two the argument changes. A pair of tori will agree
closely enough on distances that the crossings can be cheap,
yet disagree about the directions where an extension estimate
can be sharp. We give the general result here and prove it
in Section~\ref{sec:torus} after examining the simpler case
of exact agreement.

\begin{statementblock}{Theorem}{torus}{All finite exponents above two}
Fix $2<q<\infty$. For some $c_q'>0$ and all sufficiently
large $M$, a metric space of at most $M$ points is the disjoint
union of two subsets that embed isometrically into $\ell_q$,
yet its $L_q$ distortion is at least
$(\log M)^{c_q'}$. There is also a countable
example with no bi-Lipschitz embedding into $L_q$.
\prooflink{torus}{Proof}
\end{statementblock}

Can the crossings even have cost zero? Identify two linear
isometric copies of a common space inside two finite-dimensional
$\ell_q$ spaces. Keep the original distances on each side.
For a cross pair take the minimum length through a common point.
This defines a metric since an excursion cannot save length.

\begin{statementblock}{Theorem}{even}{Gluing along a linear subspace}
For $1\le q<\infty$ every such gluing has $c_q\le2$ unless
$q$ is an even integer at least four. At each exceptional $q$,
for some $\gamma_q>0$ and every sufficiently large $M$, a gluing
contains a subset of at most $M$ points with
$c_q\ge(\log M)^{\gamma_q}$. At each such $q$ a countable
metric space with no bi-Lipschitz embedding into $L_q$ is
covered by two pieces that each embed isometrically in $\ell_q$.
\prooflink{even}{Proof}
\end{statementblock}

Thus below two the restriction on how the pieces meet changes
the answer. The same happens just above every exceptional integer.

\begin{statementblock}{Theorem}{interval}{Beyond the even exponents}
For every even integer $p\ge4$ there are $\epsilon_p,\gamma_p>0$
such that, for all sufficiently large $M$, a metric on at most
$M$ points has the following property. For every $p<q\le
p+\epsilon_p$, raising the distances to $p/q$ gives two pieces
each isometric to a subset of $\ell_q$, while their union has
$c_q\ge(\log M)^{\gamma_p}$.
\prooflink{interval}{Proof}
\end{statementblock}

Write $U_q(M)$ for the supremum of $c_q$ over unions of two
isometric $\ell_q$ pieces with at most $M$ points. For $M\ge4$
our bounds near two have absolute constants,
\[
\begin{aligned}
 1+\log U_q(M)&\asymp 1+(2-q)\log\log M &&(1\le q\le2),\\
 1+(q-2)^2\log\log M&\lesssim \log U_q(M)
 \lesssim 1+(q-2)\log\log M &&(2\le q\le3).
\end{aligned}
\]
Above two the bounds leave open, for instance, boundedness
when $q-2=(\log\log M)^{-3/4}$. Section~\ref{sec:rank} shows
why phase matching and a cheap correction in our construction
cost a second factor of $q-2$. For extension itself the
transition is linear. When $q\ge2$ and $(q-2)\log\log M\to t<\infty$,
the worst extension constant on $M$ points of $\ell_q$ tends to
$e^{t/4}$ by Theorem~\ref{thm:limit}. The upper bound comes from
an extension theorem in Section~\ref{sec:harmonic}. Harmonicity
lets us transfer differences along excursions in both directions.
The forward estimate prices the harmonic extension. The reverse
estimate prices the boundary data using any extension.

The linear classification in Theorem~\ref{thm:even} is unstable.
If one of the two ambient norms can change by any fixed factor
above one, only $q=2$ retains a uniform bound. Below two
we determine the resulting worst distortion in dimension $N$.
Above two we ask how close two maps on the common subspace can
get when we may change \emph{both} ambient copies by nonlinear
embeddings. Section~\ref{sec:near} gives the sharp limiting
answer in Lipschitz norm.

\subsection{The distinction at distortion one}

Makarychev and Makarychev~\cite[Question~5]{mm} ask this
question for isometric pieces. They prove a uniform bound
at $q=2$. Ostrovskii and Randrianantoanina~\cite[Problem~1.9]{or}
also ask about finite distortion without a uniform bound.
Li~\cite[Theorem~1]{li} gives a negative answer at $q=1$
when each piece has distortion at most three. His example
has the additional structure of two linear subspaces.
Here we require exact preservation of both pieces and allow
general finite metrics.

At even integers above two, failure of isometric linear
amalgamation is classical. Positselskii and Tokarev~\cite[Theorem~14]{pt}
already use polygons representing a Euclidean plane.
Randrianantoanina~\cite[Theorem~1 and Section~3]{rand} studies
extension of isometries and complementability. In fact a bounded
projection $P$ onto the common subspace on just one side suffices
for bounded loss in gluing two spaces along a linear isometry $I$.
Map $x$ to $(x-Px,I(Px))$ and $y$ to $(0,y)$ in the direct sum.
For a cross pair the sum of the two coordinate distances is the
length of the path via $Px$. Conversely the map is Lipschitz
on both pieces, hence on their gluing. Thus even an uncomplemented
copy on the other side need not cause a large loss. Section~\ref{sec:even}
finds a loss in one plane that multiplies under tensor products,
then detects it on finite sets by smoothing.

Below two we compare two lists of projections of a Gaussian parameter.
A cut in one list jumps only across faces normal to its own
rows. A crossing makes two cuts agree most of the time, so
their smoothed gradients must also be close on average.
Sparse combinations of the two sets of normals cannot explain
the same large gradient. Integrating in time turns this
conflict into a lower bound. The use of rounded coordinates
is related to the interface argument in~\cite[Proposition~5.1]{oa}.
The metric here is given by paths and need not have negative type.

\subsection{Why it suffices to test cuts below two}

For bit labels at Hamming distance $D$ the $\ell_q$ distance
is $D^{1/q}$. To bound the distortion of their union from below
we use $c_q\ge c_1$. Indeed every finite subset of $L_q$ for
$1<q<2$ embeds isometrically in $L_1$. To see this, write
$|a|^q$ as a constant times the integral of $1-\cos(ta)$ against
$t^{-1-q}\,dt$ on the positive half-line. The circle coordinates
and integration in the underlying measure exhibit the $q$th
power of the distance as squared Hilbert distance. Thus
$\exp(-\|x-y\|_q^q)$ is positive definite by the exponential
Gram series. On the finite-dimensional span, Bochner's theorem
gives a random linear functional with this characteristic
function. Its first absolute moment at $x$ is proportional to
$\|x\|_q$ by the same integral at exponent one, since
$\int_0^\infty(1-e^{-t^q})t^{-2}\,dt$ is positive and finite.
At $q=1$ use the identity.

\section{A comparison for two rounded charts}\label{sec:1}

A common parameter can have two very different descriptions. Suppose two observers encode the same Gaussian point by lists of rounded projections. The entries of a list can change one at a time. A scalar function of the first list therefore has jumps normal to the first set of hyperplanes. A function of the other list has a different set of normals. We will compare the functions by integrating their \textbf{squared} gradient discrepancy over all smoothing times. For cuts the entire bill is one disagreement probability.

A function \(\psi:[0,\infty)\to[0,\infty)\) is metric preserving if composing it with any metric gives a metric.

\begin{statementblock}{Theorem}{frames}{Two lists of projections}

Take an integer \(k\) sufficiently large and \(C_0 k\le N\le T\le k^4\) with \(N\) integral. Put \(H=\sqrt{\log(eN/k)/k}\). There is a finite weighted graph metric \(d\) on at most \(\exp(Ck\log k)\) points with distances off the diagonal in \([1,CT]\). It is a union of two pieces of bounded \(L_1\) distortion. For any metric-preserving \(\psi\) and \(a>0\),

\[ c_1(X,\psi\circ (a d))\gtrsim
 \frac{\psi(aT)}{T H\psi(a)+\psi(aW)} .\]

One can take \(W=N\). Alternatively, taking \(W=N+T\sqrt{k/N}\), both pieces embed \textbf{isometrically} in \(\ell_1\). In either case the same metric works for all \(\psi,a\).

\prooflink{frames}{Proof}\end{statementblock}

\subsection{A pair of frames}\label{a-pair-of-frames}

\begin{namedproof}{Theorem}{frames}{Proof}

Choose two \(N\) by \(k\) matrices \(J_s\) with rows \(u_{si}\) of norm at most two and no two parallel. For \(s=1,2\) require

\[ \left|\frac{\sqrt k}{N}\|J_s z\|_1-\sqrt{2/\pi}\,|z|\right|
       \le C\sqrt{k/N}\,|z| .\]

We also need the following inequality for arbitrary coefficient vectors \(b_1,b_2\) and \(v_s=J_s^\top b_s\),

\[       |v_1|\le C H(\|b_1\|_1+\|b_2\|_1)+C|v_1-v_2|.\]

To see existence, use independent standard Gaussian entries divided by \(\sqrt k\). For the first estimate write \(g_i\) for the unscaled rows. The expected supremum of the absolute centered sum of \(|\langle g_i,z\rangle|\) over the unit ball is at most \(4\sqrt{Nk}\). Indeed subtract an independent copy, insert independent random signs by exchangeability, and use the triangle inequality. For a single signed sum bound the absolute supremum by the two one-sided suprema. Removing an absolute value inside the sum can only increase the expected one-sided supremum. Conditional on the other terms \(a_z\), the average over this sign is half the supremum over \(z,w\) of \(a_z+a_w+|t_z|-|t_w|\), with \(t_z=\langle g_i,z\rangle\). Replace the last difference by \(|t_z-t_w|\) and exchange \(z,w\) as needed. After all replacements use the expected length of the signed sum of the rows. Markov\textquotesingle s inequality suffices, taking \(C\) large and then \(C_0\) large enough for the error factor to be smaller than \(\sqrt{2/\pi}/2\).

For the second estimate, \(A=[J_1^\top,-J_2^\top]\) satisfies \(|x|/2\le |Ax|\le2|x|\) on vectors with at most \(r=\lfloor c k/\log(eN/k)\rfloor\) nonzero entries, with probability tending to one. For each unit vector use the chi-square moment generating function \((1-2t)^{-k/2}\) for \(k|Ax|^2\). The probability of leaving \([3/4,5/4]\) in norm is at most \(2e^{-c' k}\). A \(1/16\)-net on each support needs at most \(33^r\) points by disjoint balls. Sum over at most \((2eN/r)^r\) supports, taking \(c\) small. Approximation first bounds the operator norm by \((5/4)/(1-1/16)\) and then gives the lower bound. This also bounds the row lengths.

Sort \(b=(b_1,b_2)\) by decreasing absolute value into packets of \(r\) entries. The sum of Euclidean lengths after the first packet is at most \(\|b\|_1/\sqrt r\) by comparison with each preceding packet. Thus the length of the first packet is at most \(2|Ab|+4\|b\|_1/\sqrt r\). Apply the upper estimate to each packet restricted to the first chart. This proves the second assertion.

\subsection{The metric and the two pieces}\label{the-metric-and-the-two-pieces}

Take the open ball \(B\) of radius \(3\sqrt k\) in \(\mathbb R^k\). The points in piece \(s\) are the tagged vertices \((s,x_s(z))\) with distinct labels

\[       x_s(z)=\left\lfloor (T/N) J_s z\right\rfloor,\quad z\in B,\]

with the floor taken entrywise. Omit all parameters on rounding hyperplanes in either list. These hyperplanes number at most \(C(N+T\sqrt k)\). Their complement has at most \(\sum_{j=0}^k\binom{C'}{j}\) cells for \(C'\) planes, by adding one plane at a time and counting new regions on that plane. This gives the claimed cardinality.

Within each piece put edges at the integer \(\ell_1\) distances. Join labels at the same parameter across the pieces by edges of length \(C_2 W\) and take shortest paths. Write \(D_s(z,y)=\|x_s(z)-x_s(y)\|_1\). Uniformly,

\[ \left|D_s(z,y)-\sqrt{2/\pi}\,(T/\sqrt k)|z-y|\right|
            \le N+C(T/\sqrt k)\sqrt{k/N}\,|z-y|.\]

Thus \(D_1\le C(D_2+N)\) and conversely. Every excursion to the other piece can be replaced by one edge at bounded cost relative to the excursion, since the two crossing edges pay for the additive term. Applying this to maximal excursions gives the claimed bounded distortion. For the larger \(W\), \(|D_1-D_2|\le 2 C_2 W\) for a suitable absolute \(C_2\). No excursion can shorten a distance. The diameter bound follows from the same display and a single crossing.

\subsection{A heat estimate which charges crossings just once}\label{a-heat-estimate-which-charges-crossings-just-once}

Use standard Gaussian measure and write \(P_t\) for heat with correlation \(e^{-t}\). For a cut write \(f_s(z)\) for its value at \(x_s(z)\) inside the ball and zero outside. The omitted planes are null. Set \(G_s=\nabla P_t f_s\). The distributional gradient of \(f_s\) on each interior face is its signed jump times the unit normal, integrated against surface measure. This follows by integrating by parts over each cell. There is also a boundary term on the sphere. Intersections of faces have zero surface measure. Smoothing this identity gives

\[    G_s=J_s^\top b_s+e_s ,\]

where \(e_s\) comes from the sphere. A face perpendicular to \(u_{si}\) contributes to \((b_s)_i\) its jump divided by \(|u_{si}|\), integrated against the Gaussian transition density on that face and multiplied by \(e^{-t}\). Indeed differentiating the kernel in its starting point equals \(-e^{-t}\) times differentiation in the endpoint.

Take a contraction of the transformed metric into \(L_1\) and decompose its distances into cuts of nonnegative weights by integrating thresholds coordinatewise. Orient every cut to vanish at a fixed vertex. Write \(\sum_f\) for the weighted sum. With \(\mathbb E\) over the starting Gaussian,

\[ \begin{aligned}
   \sum_f\mathbb E\|b_s\|_1 &\lesssim e^{-t} T\psi(a),\\
   \sum_f\mathbb E|e_s| &\lesssim e^{-t}e^{-c k}\psi(aT).
 \end{aligned}\]

Indeed the transition density averages to the stationary density even on a face. Across an interior face the chart changes by one, so the weighted jumps in absolute value cost at most \(\psi(a)\). For a given row its integrated face weights without jumps are bounded by the sum of the densities of \(\langle u_{si},Z\rangle\) at multiples of \(N/T\), where \(Z\) is standard Gaussian. This sum is \(O(T/N+1)\) by monotonicity on each half-line and the lower row norm bound from the sparse estimate. At the sphere the weighted boundary values are bounded by the transformed diameter, using the common zero vertex. The Gaussian surface area there is \(O(e^{-ck})\), by the radial density proportional to \(r^{k-1}e^{-r^2/2}\), comparing to its integral on \([\sqrt k,\sqrt k+1]\). We use subadditivity and \(\psi(x)\le2\psi(y)\) for \(0<x\le2y\), both consequences of preserving triangles.

The gradient of heat of any indicator has length at most \(c_t=e^{-t}/\sqrt{1-e^{-2t}}\) by differentiating in a unit direction and using the first absolute Gaussian moment. Apply the frame inequality and absorb the product with the gradient difference by \(2uv\le u^2+v^2\), after rescaling. This gives

\[ |G_1|^2\lesssim c_t H(\|b_1\|_1+\|b_2\|_1)
             +c_t(|e_1|+|e_2|)+|G_1-G_2|^2 .\]

Now \(2\int_0^\infty\mathbb E|\nabla P_t h|^2\,dt
=\operatorname{Var}(h)\) by differentiating the second moment and Gaussian integration by parts, with the endpoints obtained by convergence in second norm. Use this first for \(f_1\), then for \(f_1-f_2\). Since \(c_t e^{-t}\) is integrable,

\[ \sum_f\operatorname{Var}(f_1)
  \lesssim TH\psi(a)+e^{-ck}\psi(aT)
                      +\sum_f\mathbb E|f_1-f_2|^2 .\]

The last term costs \(O(\psi(aW))\) by the matching edges and the indicator identity \(|f_1-f_2|^2=|f_1-f_2|\). The exponential error is absorbed since \(T\le k^4\). Two independent Gaussians lie in \(B\) and are separated by at least \(\sqrt k\) with probability bounded below. If \(T\ge C_3 N\), their first labels then have graph distance at least \(cT\). Hence a contraction of distortion \(K\) gives a left side at least \(c'\psi(aT)/K\) by the independent-copy formula for variance. When \(T<C_3 N\) the bound follows from \(K\ge1\) by subadditivity. This proves the theorem.\end{namedproof}

\section{Taking powers before gluing}\label{sec:2}

\begin{namedproof}{Theorem}{union}{Proof}

Write \(D_s\) for the number of differing bits in a pair of sign lists. One can glue the lists at cost comparable to the discrepancy of \(D_1,D_2\) and then raise all distances to the power \(p\). Or one can put lengths \(D_s^p\) on edges first. In the latter construction the crossing pays only for the discrepancy of the powers. We quantify the saving.

Take \(C_0 k\le N\le k^4\). Use the two frames from the sparse estimate, with \(H=\sqrt{\log(eN/k)/k}\). We only need that estimate, so we can permute the pooled rows. Label every \(z\in\mathbb R^k\) off the hyperplanes by the signs of \(J_s z\). In each piece use the distinct labels tagged by the piece. There are at most \(2(eN/k)^k\) vertices in total.

\subsection{How close are the two counts?}\label{how-close-are-the-two-counts}

Pair the \(2N\) rows arbitrarily and independently swap the rows of each pair between the two lists with probability one half. There is a choice such that, simultaneously for all parameter pairs with \(m=D_1+D_2>0\),

\[             |D_1-D_2|\lesssim\sqrt{km\log(2eN/m)} .\]

In the original order let \(u\) be the binary word of length \(2N\) recording the rows whose signs differ on the parameter pair. The discrepancy after swapping is \(Z_u=\sum_i\varepsilon_i(u_{1i}-u_{2i})\) for independent uniform signs \(\varepsilon_i\). Write \(h\) for normalized Hamming distance. For \(Z_u-Z_v\) the sum of squared coefficients is at most \(4N h(u,v)\).

In this family any set of \(L\ge2\) words separated by more than \(\delta\) in \(h\) satisfies \(\log L\lesssim k\log(e/\delta)\) for \(0<\delta<1\). Indeed some \(r=\lceil3\log L/\delta\rceil\) sampled positions distinguish all the words, since each collision has probability at most \(e^{-\delta r}\). For \(r<k\) this suffices. Otherwise count the two sign patterns on these positions by the hyperplane bound to get \(L\le(er/k)^{2k}\). Substitution gives \(x\le2\log(Cx/\delta)\) for \(x=(\log L)/k\), which implies the claim.

For \(j\ge0\) take maximal such packings at separation \(4^{-j}\) containing zero, starting with just zero. Approximate each word at this distance by a packing word, preferring zero when possible. Successive approximations are at distance at most \(5\cdot4^{-j}\) for \(j\ge1\). Simultaneously for all such successive pairs the increments of \(Z\) are at most

\[                    C2^{-j}\sqrt{Nk(j+1)}\]

in absolute value for some choice of swaps. Indeed the sign moment bound \(\cosh t\le e^{t^2/2}\) gives failure probability at most \(2e^{-c C^2 k(j+1)}\) per pair. The packing bound allows a union over all pairs and levels. At \(j_0=\lfloor\log_4(2N/m)\rfloor\) the approximation is zero. Eventually it is exact. Summing the increments after \(j_0\) proves the discrepancy estimate.

For \(1/2<p\le1\) it follows that

\[            |D_1^p-D_2^p|\le C_p \sqrt k\, N^{p-1/2}.\]

Indeed divide both counts by their maximum and use \(1-t^p\le1-t\) on \([0,1]\). This costs at most a factor \(2m^{p-1}\) on the original discrepancy. Now \(t^{p-1/2}\sqrt{\log(e/t)}\) is bounded on \((0,1]\) for fixed \(p>1/2\). A single union bound over all cells would lose a factor of order \(\sqrt{\log(N/k)}\) even for large \(m\).

\subsection{Two choices of crossing length}\label{two-choices-of-crossing-length}

For the fixed-exponent example put lengths \(D_s^p\) within pieces and join labels of each common parameter at cost \(B=C_p\sqrt k\,N^{p-1/2}\). Use shortest paths. Every excursion costs at least the direct within-piece distance by the last estimate and the triangle inequality. Thus these are isometric subsets of \(\ell_q\) by the bit encoding, with \(q=1/p\). For the second example build the graph at exponent one with crossing cost \(C_1\sqrt{kN}\), then take the power \(p\) of the metric. The within-piece distances are again \(D_s^p\), and now \(B=(C_1\sqrt{kN})^p\) is the distance between matched labels. In either case denote the resulting metric by \(\rho\).

We claim

\[      \frac{N^p}{NH+B}\lesssim c_1(X,\rho)
           \le c_q(X,\rho)\lesssim 1+\frac{N^p}{B}.\]

For the lower bound apply the heat argument to these sign lists on all of Gaussian space. There is no boundary term. Each row contributes faces on one plane at level zero with Gaussian marginal density \(O(1)\) and the weighted jumps cost at most one. Thus the integrated estimate for a contraction has right side \(O(NH+B)\). Two independent Gaussian parameters have expected first Hamming distance \(N/2\) by symmetry in each row. With probability at least \(1/3\) it is at least \(N/4\). This gives the left side by the same variance formula.

For the upper bound put \(R=B^{1/p}\). In each piece take the parity of the label bits with independent Poisson counts of mean \(1/R\). It differs on a pair with probability \((1-e^{-2D_s/R})/2\). Encode these finitely many possible cuts by indicator coordinates with \(q\)th powers of the weights equal to \(R\) times their probabilities. Add a coordinate \(B\) private to each piece and use disjoint supports. Within pieces the resulting distances are comparable to \(\min(D_s^p,B)\). Across pieces they are comparable to \(B\), while the true distances lie between \(B\) and \(B+N^p\) by one matching edge. This proves the claim.

In the fixed-exponent construction choose

\[             N=\left\lceil(k^2/\log k)^{1/(3-2p)}\right\rceil .\]

Then \(N/k\) tends to infinity, \(NH\lesssim B\) and the order is \(\sqrt{N/k}\) up to constants depending on \(p\). In the second construction choose

\[             N=\left\lceil(k^{1+p}/\log k)^{1/(2-p)}\right\rceil .\]

Again \(NH\lesssim B\) and the order is now \((N/k)^{p/2}\). Both choices fit the point budget. For \(p<1\) the first exponent of \(k\) is strictly larger since \((2-p)-p(3-2p)=2(1-p)^2\). The reverse bounds concern these graphs only.\end{namedproof}

\section{The approach to two}\label{sec:3}

The factor hidden in the discrepancy estimate grows as $p$
decreases to $1/2$. We can pay for it by adjusting the number
of rows. This gives an absolute constant in the lower bound of
Theorem~\ref{thm:union} for all $1\le q<2$ and all sufficiently large $M$,
independently of $q$.

Put $u=2p-1$, $L=\log k$ and $D=(k^u/L)^{1/(2-u)}$.
We want distortion at least a constant times $\sqrt D$.
A two-point space suffices when $D$ is bounded by a large
absolute constant. Otherwise take
\[
 N=\lceil kD/u\rceil,\qquad
 B=C u^{-1/2}\sqrt{k}\,N^{p-1/2}.
\]
Indeed the square of the factor depending on $p$ is controlled
by $\sup_{0<t\le1}t^u\log(e/t)\le C'/u$. Thus these crossing
lengths preserve both pieces exactly. We have $uL\ge\log L$,
so $1/u\le L$ and $C_0k\le N\le k^4$ for large $k$. Moreover
$\log(eD/u)\lesssim uL$. The two terms in the denominator of
the sign estimate now satisfy
\[
 \left(\frac{NH}{B}\right)^2
 \lesssim u k^{-u}(D/u)^{2-u}\log(eD/u)
 = u^{u-1}\frac{\log(eD/u)}{L}\lesssim 1.
\]
All constants in the sign heat bound are absolute. Hence
$c_1(X,\rho)\gtrsim N^p/B\asymp\sqrt D$. The parity construction
also gives $c_q(X,\rho)\lesssim\sqrt D$ for these examples.

\section{Choosing the space before the exponent}

For $1\le q\le2$, $M\ge 3$ and $u=2/q-1$ we have
\[
 \boxed{\quad 1+\log U_q(M)\asymp 1+u\log\log M .\quad}
\]
In particular the worst distortion stays bounded along a sequence
exactly when $(2-q)\log\log M$ stays bounded. The comparison
is on logarithms. It does not determine the optimal power
of $\log M$ at fixed $q$.

\subsection*{Where the extra logarithm went}

The first crossing rule pays for small angles. The second
rule works on the original Hamming distances. Its key advantage
near two is that the entropy cost is $\log(eN/k)$, which can
be much smaller than $\log k$.

Use one unpowered metric $d$ for all $q$. Take the second
crossing rule in the proof of Theorem~\ref{thm:union} at
$N=2^j\lceil C_0 k\rceil$ from $j=0$ through the first value
above $k^2$. Put $p=1/q$, $z=u\log k$ and
\[
 R=\left(\frac{e^z}{1+z}\right)^{1/(2-p)}.
\]
When $kR$ is below our list, $R$ is bounded and distortion
one suffices. Otherwise round $kR$ up to the next listed
value, possible since $R\le k$. At this value $B=(C_1\sqrt{kN})^p$,
so the comparison gives
\[
 \left(\frac{NH}{B}\right)^2
 \lesssim k^{-u}R^{2-p}\log(eR)
 =\frac{1+\log R}{1+z}\le1,\qquad
 c_q(X,d^p)\gtrsim \frac{N^p}{B}\gtrsim R^{p/2}.
\]
Now $\log R=(z-\log(1+z))/(2-p)$ grows at least linearly
for $z\ge 3$, and $\log k\asymp\log\log M$ for large $M$.
The $O(\log k)$ components fit within $M$ vertices by taking
$c$ small. Bounded sizes need only a pair.

For each component $j$ choose $R_j$ at least its diameter
and the number of bits in either label. Put distance $R_i+R_j$
between different components. In each piece replace its $b$
bits by signs of magnitude $1/2$ and append one coordinate
$(R_j-b\,2^{-q})^{1/q}$. Pairwise distances in the piece
remain the prescribed powers. Each vector has $q$th power
of its norm equal to $R_j$, so disjoint coordinate supports
realize the cross distances after taking powers. Joining the
components for a sequence $k\to\infty$ gives a countable example
for every $1\le q<2$ with the same underlying metric. Restriction to
the finite examples rules out any bi-Lipschitz embedding of the
powered union into $L_q$.

\subsection*{Why the union stays bounded inside the window}

A bound depending arbitrarily on $q$ cannot locate the window.
Instead use Theorem~\ref{thm:limit} below. For $4/3\le q\le2$
it extends maps on at most $M$ sites of $\ell_q$ into $\ell_q$
with loss at most $(C\log M)^{1/q-1/2}$. Apply this in both
directions, using each isometry as coordinates on its piece.
The normed-space union theorem~\cite[Theorem~4.3]{mm} is linear
in the sum of the extension losses. Its target combines two
copies and a line, so passing to their $\ell_q$ sum costs an
absolute constant. Thus
\[
 U_q(M)\lesssim(\log(eM))^{u/2}.
\]
For smaller $q$, $u\ge1/2$ and Bourgain's $O(\log M)$
Hilbert bound~\cite{bourgain} suffices. Finite-dimensional
Hilbert space embeds isometrically in $L_q$ by normalized
Gaussian linear functionals.

\section{Transferring differences along excursions}
\label{sec:harmonic}

Above two we need to estimate an extension into $L_q$.
Prescribing the same value at a million sites need cost no
more than prescribing it once. To see why, put prices on the
pairs whose stretches matter and merge equal values before
estimating any entropy.

Write $M_2(X)$ for the least $M$ such that every finite
stationary reversible chain $(Z_i)$, map $a$ of its states
to $X$ and integer $t\ge1$ satisfy
\[
 \mathbb E d(a(Z_0),a(Z_t))^2
 \le M^2t\,\mathbb E d(a(Z_0),a(Z_1))^2.
\]
\begin{statementblock}{Theorem}{harmonic}{Counting distinct values}
Let $2\le q<\infty$. A $1$-Lipschitz map into $L_q$ from a
nonempty subset of a metric space $X$ of finite Markov type
two constant, taking at most $r$ distinct values, $r\ge2$,
extends to $X$ with values in their convex hull and constant
at most
\[
                  M_2(X)(C\log r)^{1/2-1/q}.
\]
The constant $C$ is absolute. For any Banach target the same
conclusion holds with exponent $1/2$.
\prooflink{harmonic}{Proof}
\end{statementblock}

Write $E_q(M)$ for the worst Lipschitz extension constant from
a subset of an at most $M$-point subset of $\ell_q$ into
$\ell_q$, extending to that finite domain.
Since $M_2(\ell_q)\le\sqrt{q-1}$ for $q\ge2$
by~\cite[Lemma~3 and Section~4]{maurey}, the union theorem
\cite[Theorem~4.3]{mm} applied in both directions gives
\[
                 U_q(M)\lesssim E_q(M)\le \sqrt{q-1}(C\log(eM))^{1/2-1/q}
                  \qquad(2\le q<\infty).
\]
Here the prescribed
values lie in $\ell_q$, so the convex hull stays in $\ell_q$.
Thus for each fixed $2<q<\infty$, Theorem~\ref{thm:torus}
gives
\[
            \log U_q(M)\asymp_q\log E_q(M)\asymp_q\log\log M
                       \qquad(M\to\infty).
\]
Theorem~\ref{thm:limit} gives a stronger lower bound for
extension. Unlike a union embedding, an extension must keep
the prescribed values.

\begin{namedproof}{Theorem}{harmonic}{Proof}
Take a finite sample $V$ with data $f$ on $T\subset V$.
Write $\partial_e$ for a difference in a fixed orientation.
For any nonnegative prices $B$ on unordered pairs we will
find an extension $g$ into the indicated convex hull with
\[
 E_B(g)\le M_2(X)^2(C\log r)^{1-2/q}
                         \sum_{xy}B_{xy}d(x,y)^2,
 \qquad E_B(g)=\sum_e B_e\|\partial_e g\|_q^2 .
\]
The coordinatewise majorants of the squared difference vectors
of extensions form a closed convex set by compactness and
convexity of squared norms. Separation from the desired vector
of upper bounds would give nonnegative prices contradicting
this estimate. Thus one map works on all pairs. Compactness
in the product of the convex hulls then gives the extension
to all of $X$. We may assume nonconstant data and connected
prices, adding small positive prices and taking limits.

\paragraph{First price the boundary.}
The excursion estimate below is the trace inequality
of Ma~\cite[Lemma~1]{ma}. We give the argument to keep track of
the boundary form when repeated values are identified.
Use transitions $P_{xy}=B_{xy}/s_x$ where $s_x=\sum_yB_{xy}$.
For $x,y\in T$ let $D_{xy}=s_x\Pr_x(Z_\sigma=y)$ with
$\sigma$ the first positive visit to $T$. Reversal gives
symmetry. Dropping loops, we have
\[
                 E_D(f)\le M_2(X)^2\sum_{xy} B_{xy}d(x,y)^2.
\]
Indeed, at each boundary site hold with probability $1-t^{-2}$
and otherwise use $P$. This multiplies boundary masses by
$t^2$ without changing off-diagonal conductances. Apply Markov
type at time $t$ to the inclusion of $V$, multiply by the
total new mass and divide by $t$. For an excursion of length
$j\le t$ between distinct boundary sites, allow only holds
before and after it. Its contribution is its original path
weight (including the starting mass) times the squared
endpoint distance times
\[
               (t-j+1)t^{-1}(1-t^{-2})^{t-j}.
\]
These events are disjoint. Let $t\to\infty$, use Fatou and
cancel the factor two for oriented pairs. The data are
$1$-Lipschitz, proving the bound.

Merge sites of $T$ with the same value, adding parallel
conductances and dropping loops in both forms. This preserves
$E_D(f)$ and the energy of any extension lifted from the
quotient. To see what else survives, extend scalar boundary
data by expectation at first hit. The $B$-Laplacian of this
harmonic function vanishes in the interior. At a boundary
site it equals the $D$-Laplacian of the data by conditioning
on the first step. Merging just sums these boundary equations.
The harmonic function minimizes the quadratic energy by
expansion about it, so $E_D\le E_B$ on real functions.

\paragraph{A walk transfers differences in both directions.}
Ma~\cite[Section~2]{ma} pairs antisymmetric path increments
with endpoint differences. Here we condition on both endpoints
and use the resulting operator in both directions.
We no longer need the original metric on $V$. Keep $B,D,T$
for the merged graph, trace and boundary. Use the unnormalized
Laplacian $(Lv)_x=\sum_y B_{xy}(v_x-v_y)$.
Write $\pi_x$ for the law of the first boundary hit from $x$,
with $\pi_t=\delta_t$ at each boundary vertex. The harmonic
extension is $g(x)=\sum_t\pi_x(t)f(t)$.

Orient differences by $\partial_{xy}v=v(x)-v(y)$. Regard edge
functions as antisymmetric arrays with squared norm
$\frac12\sum_{xy}B_{xy}|a_{xy}|^2$, and similarly for $D$.
For a boundary array $b$ put
\[
 (Sb)_{xy}=\sum_{t,u}\pi_x(t)\pi_y(u)b_{tu}.
\]
Then $S\partial f=\partial g$. We claim
\[
 \|S\|_{L_2(D)\to L_2(B)}\le1,\qquad S^*\partial v=\partial(v|_T)
                                                        \tag{E1}
\]
for arbitrary $v$ on the graph. Thus we can recover boundary
differences even from a function that is not harmonic.

Weight excursions starting at $t$ by $\sum_y B_{ty}$ times
their walk probability. The mass of excursions from $t$ to $u$
with a marked traversal of $xy$ is
\[
                    \pi_x(t)B_{xy}\pi_y(u).
\]
Reverse the path up to the marked edge and sum the two hitting
probabilities independently. Thus only supported boundary pairs
matter in $S$, since diagonal entries vanish. Pairing with $a$
shows that $(S^*a)_{tu}$ is the conditional mean of the sum of
$a$ along an excursion given its endpoints. Reversal makes
this mean antisymmetric. Gradients telescope, proving the
second part of (E1).

Subtract from $a$ its orthogonal projection in $L_2(B)$ onto
gradients of functions vanishing on $T$. This preserves every
excursion sum. The remainder $a'$ has $\sum_yB_{xy}a'_{xy}=0$
at every interior vertex by orthogonality. Thus after the first
step each stopped increment has conditional mean zero. All
cross terms in the second moment vanish. The marked-edge
calculation summed over endpoints including returns counts
$xy$ with mass $B_{xy}$. Jensen's inequality gives
$\|S^*a\|_{L_2(D)}^2\le\|a'\|_{L_2(B)}^2\le\|a\|_{L_2(B)}^2$.
Excursion lengths have geometric tails on the finite connected
graph, so truncation justifies the calculation. It works for
complex arrays as well.

\paragraph{The length of an interior edge.}
For any metric $d$ on $T$, define
\[
 l_{xy}=\tfrac12\sum_{t,u}
 |\pi_x(t)\pi_y(u)-\pi_x(u)\pi_y(t)|\,d_{tu}.
\]
This dominates $|(Sb)_{xy}|$ whenever $|b_{tu}|\le d_{tu}$.
For $|T|\le r$ we claim
\[
                \sum_e B_e l_e^2\le
          8(1+\log r)\sum_e D_e d_e^2.                       \tag{E2}
\]
Two vertices with the same hitting law cost nothing, even if
that law is spread over many distant points.

Write $H_{xy}^2=\sum_t(\sqrt{\pi_x(t)}-\sqrt{\pi_y(t)})^2$
and $w_{xy}=\sum_{t,u}\pi_x(t)\pi_y(u)d_{tu}^2$.
Factor the difference of the product probabilities into
a difference and a sum of square roots. Cauchy--Schwarz gives
$l_{xy}^2\le2H_{xy}^2w_{xy}$, since the squared Hellinger
distance between the products is twice one minus the square
of the affinity $\sum_t\sqrt{\pi_x(t)\pi_y(t)}$.

Choose a boundary point $c_x$ minimizing mean squared distance
from $\pi_x$. Put
\[
 h_x=\sum_t\pi_x(t)d_{t c_x}^2,\qquad
 a_{xy}=\sum_t\pi_y(t)d_{t c_x}^2-h_y\ge0 .
\]
The triangle inequality gives $w_{xy}\le2(h_x+h_y+a_{xy})$.
At an interior vertex harmonicity gives
$\sum_y B_{xy}a_{xy}=(Lh)_x$. At a boundary vertex $t$ the
same sum equals $(Lh)_t+\sum_uD_{tu}d_{tu}^2$, by conditioning
on the first step and using $c_t=t$. Consequently
\[
              \sum_{x,y}B_{xy}a_{xy}=2\sum_eD_e d_e^2 .
\]

Let $J_x=-\sum_t\pi_x(t)\log\pi_x(t)$ with zero terms omitted.
At every interior $x$,
\[
 (LJ)_x=\sum_yB_{xy}\sum_t\pi_y(t)
              \log\frac{\pi_y(t)}{\pi_x(t)}
        \ge\sum_yB_{xy}H_{xy}^2 .
\]
Use harmonicity for the identity and $-\log z\ge2(1-\sqrt z)$
for the inequality. Both $J$ and $h$ vanish on the boundary.
Consequently
\[
 \sum_{x,y}h_xB_{xy}H_{xy}^2\le
 \langle h,LJ\rangle=\langle Lh,J\rangle
 \le 2\log r\sum_eD_ed_e^2 .
\]
Together with $H_{xy}^2\le2$ for the terms involving $a_{xy}$,
this proves (E2), counting each undirected edge once on its left.

\paragraph{Interpolation.}
Give boundary edges mass $D_ed_e^2$ and graph edges mass
$B_el_e^2$. Omit edges of length zero, where $Sb$ vanishes
identically. Between these measures the operator
\[
                     Rb=S(db)/l
\]
contracts at two by (E1) and at infinity by the definition
of $l$. Fixing one orientation per edge identifies the arrays
with ordinary weighted spaces. Interpolation gives a contraction
at every $q\ge2$. By duality its adjoint contracts at each
exponent in $[1,2]$.

Use $d_{tu}=\|f(t)-f(u)\|_q$, positive for distinct merged
values. Apply $R$ to $\partial f/d$ coordinatewise and integrate.
The result is $\partial g/l$, so
\[
       \sum_e B_el_e^2\|\partial_e g/l_e\|_q^q\le E_D(f).
\]
H\"older and (E2) give
\[
 E_B(g)\le E_D(f)^{2/q}
      \Big(\sum_e B_e l_e^2\Big)^{1-2/q}
     \le [8(1+\log r)]^{1-2/q}E_D(f).
\]
For a general Banach target the triangle inequality applied
to the antisymmetrized sum gives $\|\partial_e g\|\le l_e$
directly. Use (E2) and the same separation argument.
\end{namedproof}

\paragraph{How much does harmonicity cost?}
For this particular transfer the exponent of $\log r$ is sharp.
Give every edge of the sign cube $\{-1,1\}^m$ weight one.
Attach one boundary leaf by a unit edge to each vertex. At the
leaf of $x$ prescribe $m^{-1/q}x$ in $\ell_q^m$. There are
$r=2^m$ values of norm one. The trace has total oriented mass
at most $r$ off the diagonal, so $E_D(f)\le2r$. Each sign
coordinate has cube Laplacian eigenvalue two. Hence the harmonic
value at $x$ is $m^{-1/q}x/3$. The cube edges alone contribute
\[
             E_B(g)\ge \frac{rm}{2}
             \left(\frac{2}{3m^{1/q}}\right)^2
             =\frac{2r}{9}m^{1-2/q}.
\]
At $q=\infty$ take $m^{1/q}=1$, proving sharpness of the
logarithm in (E2) as well. This is a lower bound on the
harmonic construction. Assigning zero at every interior vertex
costs just $r$.

\subsection{Counting nearby directions instead of points}

Call a set $\lambda$-doubling if each ball in it is covered by
$\lambda$ balls of half the radius in the set.
Write $L(\lambda)=C\log(2\lambda)$ for an absolute $C$.

\begin{statementblock}{Theorem}{local}{Local covering numbers}
Let $f:T\to L_q$, $2\le q<\infty$, be a contraction on a
nonempty subset $T$ of a metric space $X$. Suppose $f(T)$ is
$\lambda$-doubling. If $M_2(X)<\infty$, the extension cost to $X$ is at most
\[
                    M_2(X)L(\lambda)^{1/2-1/q}.
\]
The image may be infinite. The extension takes values in its
closed convex hull. For a finite image in any Banach space
the same bound holds with exponent $1/2$.

If $T$ is $\kappa$-doubling in $X=L_p$, $1\le p\le2$,
the same conclusions hold with $L(\kappa)^{1/p-1/2}$ in
place of $M_2(X)$, even if $M_2(X)=\infty$.
\prooflink{local}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{local}{Proof}
Let $\mathcal D Y$ denote the successive changes in the
conditional means of a terminal vector $Y$, including the
first conditional mean as a jump from zero. Use the norm
$\|\mathcal D Y\|^2=\sum_j\mathbb E\|(\mathcal D Y)_j\|^2$.
We need only finite terminal ranges and may first truncate
the list at any deterministic time.

\paragraph{Learning one label.}
Consider disjoint events indexed by integers $i$, of probabilities
$P_i$, each divided into at most $N$ labels. At each time let
$z_i$ be the vector of conditional probabilities of these joint
events, with sum $p_i$. Write $\Delta$ for a single update.
We claim
\[
 \sum_j\mathbb E\left(\sum_i2^i\|\Delta z_i\|_1\right)^2
           \lesssim\log(2N)\sum_i4^iP_i.                   \tag{E3}
\]
For one $i$, counting only updates with both endpoint masses
at most $a\le1$, the sum of expected squared changes in first
norm is at most $C\log(2N)aP_i$.
Indeed take $s=1+1/\log(eN)$ and use the convex function
$\|z\|_s^2-(\|z\|_s-a)_+^2$. Its final expectation is at
most $2aP_i$. Inside the ball of radius $a$ its remainder
above the tangent plane is at least $(s-1)\|\Delta z\|_s^2$
by two differentiations and H\"older, with continuity of the
first derivative at zeros. Sum all remainders in expectation
using the zero gradient at the initial origin and
$\|v\|_1\le e\|v\|_s$. Take $a=1$ for the full bound.

For $i<k$ take $a=2^{i-k}$. On steps with both $p_k$'s
at most $a$, Cauchy--Schwarz bounds the cross sum before
weighting by $C\log(2N)\sqrt{aP_iP_k}$. All other steps
occur at or after the first crossing above $a$ by $p_k$,
an event of probability at most $P_k/a$ by stopping.
The crossing costs at most four in squared change of $z_i$,
and conditionally all its later steps cost at most $C\log(2N)$
by the same convex function. Thus the remaining cross sum
costs at most $C\log(2N)P_k/\sqrt a$. After weighting both
bounds are at most
$C\log(2N)2^{-(k-i)/2}(4^iP_i+4^kP_k)$.
Summation proves (E3).

\paragraph{A vector at each label.}
Let $Y$ take a value of norm at most $2^i$ on each label
in event $i$, and zero elsewhere. Then (E3) bounds the squared
norm of $\mathcal D Y$ in any Banach space. For $L_v$,
$2\le v<\infty$, we have
\[
 \|\mathcal D Y\|\le (C\log(2N))^{1/2-1/v}
                    \Big(\sum_i4^iP_i\Big)^{1/2}.          \tag{E4}
\]
Divide each label value by $2^i$. For a resulting unit-ball
function $u$ use $\operatorname{sgn}(u)|u|^{v(1-z)/2}$ on
$0\le\Re z\le1$, preserving zero and using phase for sign.
Restore $2^i$ and apply $\mathcal D$. On the left orthogonality
in Hilbert space gives constant one. On the right use (E3) in
$L_\infty$. Apply the three-lines theorem at $1-2/v$. Pair
bilinearly with a dual test, preserving each $L_{v'}$ norm
as a multiplier and raising the normalized modulus to
$v'(1+z)/2$ with its phase unchanged. This keeps the outer
second norms fixed. Simple functions suffice by approximation.

\paragraph{The exit vector.}
For a fixed starting site $t$ let $u$ be the eventual return
site and $x=f(t)-f(u)$ for a map into $L_p$ with
$\lambda$-doubling image. Write $r=\|x\|_p$ and
$Y_v(x)=r\operatorname{sgn}(x)|x/r|^{p/v}$, zero at zero.
For $1/4\le p/v\le1$, $v\ge2$, we claim
\[
     \|\mathcal D Y_v(x)\|\lesssim
          (\log(2\lambda))^{1/2-1/v}(\mathbb E r^2)^{1/2}. \tag{E5}
\]
Group $2^{i-1}<r\le2^i$ together. At resolution $j\ge0$
cover the possible $x$ in each group by at most
$(2\lambda)^{C(j+1)}$ sets of diameter $2^{i-j}$ by doubling.
Choose representatives within each occupied cell. Their images
approximate $Y_v(x)$ to within $C2^i2^{-j/4}$ by the scalar
H\"older inequality for signed powers after normalizing radii.
Telescope from zero and apply (E4) to each difference with
the pair of successive labels. Summing
$C2^{-j/4}\sqrt{j+1}$ proves (E5). For $Y=x$ in any Banach
space use (E3) directly to obtain exponent $1/2$.

For $2\le v\le4$ and $1\le p\le4$ the constant in (E5) can
be placed \emph{inside} the power. Interpolate from two to four,
replacing $p/v$ by $p(2-z)/4$ and evaluating at $\theta=2-4/v$.
The left norm is bounded by $(\mathbb E r^2)^{1/2}$ exactly.
The right bound at imaginary part $b$ incurs at most $C(1+|b|)$
in (E5), since the scalar power of real part $p/4$ has that
H\"older constant. Separate increments larger than half the
larger modulus and integrate the derivative otherwise.
Multiply by $\exp(z(z-\theta))$ to absorb this growth without
increasing the left norm or changing the evaluation. The dual
power in the strip test is now $v'(2+z)/4$. This gives
$L(\lambda)^{1/2-1/v}$, also valid for $v\ge4$ in (E5) by
enlarging $C$.

\paragraph{From one excursion to the graph.}
Set $b_{tu}=Y_v(f(t)-f(u))$. For each start $t$ let
$h_t(x)=\sum_u\pi_x(u)b_{tu}$ on the graph. Then
\[
       (Sb)_{xy}=\sum_t\pi_x(t)(h_t(y)-h_t(x)),
\]
since the discarded term is zero by antisymmetry.
Jensen and the marked traversal identity above bound the
oriented squared energy of $Sb$ by the sum over excursions
of squared changes of $h_t$. These are exactly the conditional
mean increments of the exit vector, starting with the first
step as the first revelation from zero since $h_t(t)=0$.
Consequently
\[
     \|Sb\|_{L_2(B;L_v)}
        \le L(\lambda)^{1/2-1/v} E_D(f)^{1/2}.             \tag{E6}
\]
Both oriented sums count each edge twice. The same argument
works for a Banach target with exponent $1/2$.

For the forward estimate take $p=v=q$. For the reverse take
$f$ to be the inclusion of the sites in $L_p$. If $4/3\le p\le2$
take $v=p/(p-1)$, so $b$ is the norming vector of each
difference with the same norm. By (E1),
\[
 E_D(f)=\langle Sb,\partial i\rangle_B
       \le L(\kappa)^{1/p-1/2}E_D(f)^{1/2}E_B(i)^{1/2},
\]
where $i$ is the inclusion of the whole sample.

For $1\le p<4/3$ use approximate norming vectors. For every
pair at distance $r$ in $(2^{j-1},2^j]$ round both sites to
a common $2^{j-5}$-net at that scale, chosen separated at the
same distance. Take a norm-one functional norming the rounded
difference, multiplied by $2^j$, choosing opposite signs on
reversal. Its pairing with the original difference is at
least $r^2/2$ by the triangle inequality. For fixed first
site there are at most $\kappa^{O(1)}$ possible vectors at
that scale by packing. Apply (E4) directly with $v=p'$,
using (E3) at infinity. The same traversal calculation and
(E1) give the reverse bound with an extra absolute factor,
absorbed since $1/p-1/2\ge1/4$.

Use that boundary data are contractive, then apply the forward
estimate and separation. For infinitely many values or sites
use ambient covers on the finite sample and choose representatives
from occupied cells. In the product argument include one
prescribed point and intersect the closed convex hull with
the resulting bounded balls at each site. These sets are
weakly compact by reflexivity for $1<q<\infty$ and the
constraints are weakly closed.
\end{namedproof}

\subsection{When the extension loss tends to one}

How much of the loss in the union theorem comes from extending
maps between the two pieces? Write $e_q(n)$ for the least
factor for extending maps from at most $n$ sites in $\ell_q$
to all of $\ell_q$, with target $\ell_q$. In the preceding
argument it matters that we kept the absolute constant inside
the exponent.

\begin{statementblock}{Theorem}{limit}{Extension near two}
For $4/3\le q\le4$, $n\ge2$ and $\alpha=|1/q-1/2|$,
\[
                     e_q(n)\le(C\log n)^\alpha .
\]
Throughout this range, for $q$ varying with $n\to\infty$, the cost
$e_q(n)$ tends to one if and only if $\alpha\log\log n\to0$.
For $2\le q\le4$ both $E_q(n)$ and $e_q(n)$ satisfy
\[
 \frac{2\alpha}{q}\log\log n-O(\sqrt\alpha)
 \ \le\ \log E_q(n)\ \le\ \log e_q(n)
 \ \le\ \alpha\log\log n+O(\alpha).
\]
Thus if $q\ge2$ and $(q-2)\log\log n\to t<\infty$, both
costs tend to $e^{t/4}$.
\prooflink{limit}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{limit}{Proof}
\paragraph{Above two.}
Use the sharp smoothness bound on Markov type quoted above.
For $2\le q\le4$,
\[
 \log M_2(\ell_q)\le\tfrac12\log(q-1)
          \le(q-2)/2=q\alpha\le4\alpha .
\]
Theorem~\ref{thm:harmonic} now gives the asserted bound, absorbing
$e^4$ into the absolute constant inside the power.

For the reverse estimate compare the exponent $(q-2)/q^2$
of Lee and Naor~\cite[Lemma~1.13]{ln} and Naor and
Rabani~\cite[(21)]{nr}. We need a finite domain of controlled
size and a leading constant tending to one. Take $q>2$,
$\eta=2\alpha=1-2/q$, $m=\lfloor\log_2 n\rfloor-1\ge1$ and
\[
        A=m^{\eta^2/2},\qquad b=\sqrt{2\eta}\,m^{-\eta/q}.
\]
In a Euclidean space put one leaf next to each cube vertex,
\[
      w_x=(Ax/\sqrt m,0),\qquad z_x=(Ax/\sqrt m,b e_x),
                  \qquad x\in\{-1,1\}^m ,
\]
where the $e_x$ are orthonormal. These $2^{m+1}$ points
embed isometrically in finite-dimensional $\ell_q$. Indeed the
average of the $q$th powers of projections onto a uniform
unit vector is proportional to the $q$th power of Euclidean
length. For finitely many differences the average is a finite
convex combination by compactness, and the coefficients can
be absorbed into the coordinates.

Prescribe $f(z_x)=x/m^{1/q}$. For Hamming fraction $u$ the
squared target distance is $4u^{1-\eta}$. The maximum of
$u^{1-\eta}-A^2u$ is
$\eta(1-\eta)^{(1-\eta)/\eta}m^{-2\eta/q}\le b^2/2$.
Thus the data are a contraction. Suppose an extension has
Lipschitz constant $D$ and write $g(x)$ for its value at $w_x$.
Then $\|g(x)-f(z_x)\|_q\le Db$. Flip coordinate $i$ to get
$x^{(i)}$. Taking the $q$-norm over uniform $x$ and counting
measure on $i$, the triangle inequality gives
\[
  2-2Db\le
  \left(\mathbb E_x\sum_i|g_i(x)-g_i(x^{(i)})|^q\right)^{1/q}
    \le 2DAm^{-\alpha}.
\]
The data contribute exactly two, and each of the two error
terms costs at most $Db$ since each flip preserves uniform
measure. As $Am^{-\alpha}=m^{-\eta/q}$ this proves
$D\ge m^{\eta/q}/(1+\sqrt{2\eta})$. Take logarithms and use
$\log m=\log\log n+O(1)$, absorbing smaller $n$ by $E_q(n)\ge1$.
This gives the claimed limit and criterion from above.

\paragraph{Below two.}
Use the finite sample and excursion prices $D$ of the
preceding proof, before merging boundary sites. For the
inclusion $i$ of this sample in $\ell_q$ we have
\[
                    E_D(i)\le (C\log n)^{2\alpha}E_B(i).
\]
Here we run the same argument backwards. On the unmerged graph
take $d_{tu}=\|i(t)-i(u)\|_q$ and $l$ as in (E2), with $r=n$.
The adjoint for the weighted measures is
$R^*a=S^*(la)/d$. Thus $R^*(\partial i/l)=\partial(i|_T)/d$
by (E1). Edges with $l=0$ can be omitted even when their
increments are nonzero, since the corresponding rows of $S$
vanish. Contractivity at $q\le2$, coordinate integration
and H\"older give
\[
 E_D(i)^{1/q}\le
 \Big(\sum_{l_e>0} B_e l_e^2\|\partial_e i/l_e\|_q^q\Big)^{1/q}
 \le E_B(i)^{1/2}\big[8(1+\log n) E_D(i)\big]^\alpha .
\]
Cancel $E_D(i)^\alpha$ when positive. This step holds all
the way down to $q=1$.

For $1$-Lipschitz boundary values $f$ we have $E_D(f)\le E_D(i)$.
Harmonic extension $g$ satisfies $(q-1)E_B(g)\le E_D(f)$.
Indeed along an excursion from $x$ to the next boundary visit,
$g(Z_j)-f(x)$ stopped there is a martingale from step one.
The conditional increase in expected squared norm dominates
$q-1$ times the second moment of the difference. This follows
by convexity of $\|u+tv\|_q^2-(q-1)t^2\|v\|_q^2$ in $t$,
obtained by two derivatives and H\"older on nonzero coordinates,
then continuity of the first derivative and finite truncation.
The first step costs its own squared norm. Sum over starting
sites with their reversible masses. The expected traversal
count of each oriented edge is its conductance, since the
weights of paths arriving at its tail since the last boundary
visit sum to the tail mass by reversal. This gives the claim.
Now $(q-1)^{-1/2}\le C^\alpha$ in this range. Separation
and compactness as before give the asserted upper bound.

\paragraph{A test with two bases.}
Assume $4/3\le q\le2$. Let $k$ be a power of two and $H$
an orthogonal matrix with
entries $\pm1/\sqrt k$, obtained by tensoring the two by two
Hadamard matrix. Write $q'=q/(q-1)$. Interpolating its
$1\to\infty$ and $2\to2$ norms gives
$\|Hx\|_{q'}\le k^{-\alpha}\|x\|_q$. Thus
$|x|^2\le\|Hx\|_q\|Hx\|_{q'}\le k^{-\alpha}\|x\|_q\|Hx\|_q$.
Consequently the map
\[
              Ax=c(x,Hx),\qquad c=2^{-1/q}k^{-\alpha/2}
\]
from Euclidean space to $\ell_q^{2k}$ is noncontracting by
the arithmetic-geometric mean and has norm at most $k^{\alpha/2}$.

On a $k^{-3}$-net of the Euclidean unit sphere prescribe
$Ax\mapsto\sum x_j\varepsilon_j$ in $L_q$ of the uniform
sign cube, a finite $\ell_q$ space. This map is a contraction
by the second moment. Any extension with constant $D$,
restricted to the source block and projected to the target
block, yields a Euclidean-valued extension of $Ax\mapsto x$
with constant $D'=3^\alpha D$. Indeed extract the sign
coefficients. The adjoint sign sum has norm at most $3^\alpha$
into $L_{q'}$ by interpolation of its second and fourth
moments. Assume $D\le k$ since larger costs suffice.

Smooth this extension by convolution in a ball of radius
$k^{-3}$. On the sphere its values at $Ax$ differ from $x$
by $O(k^{-1})$ by the net and the norm bound on $A$.
Average the derivative at $Ax$ over the Euclidean unit ball in
$x$, obtaining a linear map $[U,V]$ of norm at most $D'$.
The divergence theorem gives
\[
       c(a+b)\ge1-O(k^{-1}),\qquad
        a=\operatorname{tr}(U)/k,\quad b=\operatorname{tr}(VH)/k,
\]
since the surface-to-volume ratio is $k$. Test the adjoint
on the coordinate unit vectors $v$. Pair the two output
blocks with $v$ and $Hv$ respectively. H\"older and averaging
give
\[
               (D')^{q'}\ge |a|^{q'}+k^{-q'\alpha}|b|^{q'}.
\]
Testing instead on $v=H^\top e_j$ exchanges the two weights.
Averaging the bounds and using convexity proves
\[
          3^\alpha D\ge (1-O(k^{-1}))
               \cosh(q'\alpha\log k/2)^{1/q'}.
\]
The net needs at most $(1+2k^3)^k$ points. Take $k$ the
largest power of two below a small constant times
$\log n/\log\log n$. If $\alpha\log\log n$ is unbounded
the costs diverge on a subsequence. If it stays bounded
away from zero on a bounded subsequence, then $\alpha\to0$
there and the hyperbolic cosine gives a strict gap above
one. This proves the criterion.
\end{namedproof}

\subsection{Separate costs for sites and values}

Consider a contraction from $n$ sites in $L_p$ taking $r$
distinct values in $L_q$, where $1\le p\le2\le q<\infty$ and
$n\ge r\ge2$. Its extension to the whole source can be chosen
in the convex hull of its values with Lipschitz constant at most
\[
       [8(1+\log n)]^{1/p-1/2}\,[8(1+\log r)]^{1/2-1/q}.
\]
Indeed fix prices as above. Before merging, apply the adjoint
estimate to the inclusion into $L_p$ with exponent $p$, integrating
over the source coordinates. This bounds the square root of the
trace energy of the data by the first factor times the square
root of the original energy of the inclusion. Now merge equal
values. The trace energy of the data is unchanged. The forward
estimate applied to the harmonic extension costs the second
factor. Separation and compactness finish the argument. In
particular at $p=2$ only the number of values matters, and
at $q=2$ only the number of sites enters this bound.

For $1<p\le2<q$ and $r=n$ the power of $\log n$ here is
$1/p-1/q$. Compare the power $1/p$ for arbitrary Banach
targets in Lee and Naor~\cite[Theorem~1.12]{ln} and the
range of estimates for sequence spaces in Naor and
Rabani~\cite[(21)]{nr}. The upper and lower powers need
not match in this comparison.

\section{Two polygons that cannot be aligned}
\label{sec:even}

At $q=4$, project the plane onto three axes at angles
$0,\pi/3,2\pi/3$. The average of the fourth powers of these
projections is $3/8$ times the fourth power of the Euclidean
length. Rotating all three axes by $\pi/6$ gives exactly the
same norm. Why should it matter which triangle we used?
Each triangle has its own directions where one scalar
extension estimate is sharp. To rule out a bounded loss we
need that disagreement to recur in every tensor factor.

\begin{namedproof}{Theorem}{even}{Proof}
\textbf{When the coordinates can be aligned.}
Suppose $q$ is not an even integer above two. First embed both spaces linearly isometrically
in one $\ell_q$ so they agree on the identified points. At two
use orthogonal complements. Otherwise $q$ is not even. Write the
restricted coordinate functionals on the common space as multiples
of one representative $a$ per distinct nonzero line of functionals.
The two sums of $q$-th absolute powers agree. For every $a$ the
sum of the $q$-th powers of its absolute multipliers therefore
agrees separately. Indeed, at a point of $\ker a$ outside the
other finitely many distinct kernels, restrict to a transverse
line. All other terms are analytic there and $|t|^q$ is not.
In dimension one just evaluate at any nonzero point.

Flip signs to make the multipliers positive. Within each line
write their lists as $(u_i)$ and $(v_j)$ with common $q$-th
power sum $S$. Split the $i$-th coordinate on the first side
across $(i,j)$ with factors $v_j/S^{1/q}$, and the $j$-th
coordinate on the other side with factors $u_i/S^{1/q}$.
This preserves both norms and gives agreement. Keep coordinates
vanishing on the common space in separate summands.

Write $F$ for the resulting map. Add a scalar equal to the
distance to the common space with opposite signs on the two sides.
Both $F$ and this scalar are contractions. For a cross pair $x,y$
with distances $r,s$ to the common space, passing through a nearest
point on the closer side gives

\[
 d(x,y)\le \|F(x)-F(y)\|_q+2\min(r,s)
          \le \|F(x)-F(y)\|_q+r+s .
\]

The $\ell_q$ sum of the two maps thus has distortion at most
$2^{1/q}2^{1-1/q}=2$. This result assumes the metric defined
by the linear identification. General unions need not have that form, even for isometric pieces.

\subsection{Two realizations of the same plane}

We now treat an even integer $q\ge4$. Set $n=q-1$, $x(t)=(\cos t,\sin t)$, and use uniform probability
on the circle throughout. Write $c=\mathbb E\cos^q t$. Let the
two angles $\alpha$ be $0$ and $\pi/(2n)$. The rows of $J_\alpha$
are $a_i=x(\alpha+2\pi i/n)$, $0\le i<n$. Give $\mathbb R^n$
its normalized $\ell_q$ norm. For every $z\in\mathbb R^2$,

\[
 \|J_\alpha z\|_q^q=c|z|^q .
\]

Indeed the nonconstant Fourier modes of $\cos^q$ are even and
have absolute value at most $q<2n$, so none is a multiple of the
odd integer $n$. Let $b$ minimize
$\mathbb E(\cos t+b\cos nt)^q$, and write $c_*$ for this minimum.
The minimum exists by coercivity and is positive by orthogonality.
The derivative at zero is positive by the top Fourier coefficient
of $\cos^{q-1}t$, so $b<0$ by strict convexity and $c_*<c$.
Define

\[
 v_\alpha(t)=J_\alpha x(t)+b\cos(n(t-\alpha)){\bf 1}.
\]

Each coordinate has $q$-th moment $c_*$. For a scalar linear
functional $u$ on $\mathbb R^n$ write $w=J_\alpha^\top u$,
using the ordinary Euclidean pairing. Then

\[
 \mathbb E |u(v_\alpha(t))|^q\ \ge\ c_* |w|^q .                 \tag{1}
\]

For $w\ne0$, equality forces $w$ parallel to a row of $J_\alpha$.
In fact after dividing by $|w|$ and translating the angle the
integrand is $(\cos t+r\cos(nt+n\delta))^q$ with
$\delta=\arg w-\alpha$ and $r=b\,u({\bf 1})/|w|$.
For powers $j\ge2$ of the second cosine, the nonconstant
frequencies have magnitude at least $n>q-j$. Thus in the
expectation only even $j$ contribute among these terms, and
they do so independently of $\delta$. The linear term is a
positive constant times $r\cos(n\delta)$. Replacing it by that
constant times $-|r|$ proves (1). Equality requires $r\ne0$
and $|\cos(n\delta)|=1$. The two lists have no common row line.

\subsection{A uniform loss at one step}

For each $\alpha$ consider nonnegative functions on the circle
of the form

\[
 \frac{|w\cdot x(t)|^q}{c},
 \qquad w=J_\alpha^\top u,\qquad
 \mathbb E |u(v_\alpha(t))|^q=c_* .
\]

Take the convex hull $\mathcal A_\alpha$ of these functions.
It is compact in the finite-dimensional space of trigonometric
polynomials of degree at most $q$. Indeed the attainable pairs
$(w,b\,u({\bf 1}))$ form a linear subspace of $\mathbb R^3$,
and the moment condition fixes a norm on this subspace. By
(1), the integral of each profile is at most one. If the
integral is one, every term with positive weight in a finite
convex representation uses a unit vector parallel to a row.

For the third profile use the compact family $\mathcal H$ of

\[
 \frac{(x(t)^\top G x(t))^{q/2}}{c},
 \qquad G\succeq0,\qquad \operatorname{tr}G=1,\qquad G\in\mathbb R^{2\times2}.
\]

Each integral is at most one by convexity in the eigenvalues.
Equality forces rank one since $q/2>1$ and the two squared
projections on orthogonal eigenvectors differ almost everywhere.
Consequently there is a constant $0<\rho_q<1$ such that

\[
 \mathbb E (A(t) B(t) H(t))^{1/3}\le\rho_q                  \tag{2}
\]

for $A\in\mathcal A_0$, $B\in\mathcal A_{\pi/(2n)}$ and
$H\in\mathcal H$. Otherwise compactness and equality in
H\"older give three identical continuous profiles, each of
integral one. The third has a zero. At this zero every
positive-weight summand of each of the first two must vanish.
Their directions must therefore lie on a common line, impossible.

\subsection{Tensorization for arbitrary linear functionals}

Let $d\ge1$, $N=n^d$, $V=(\mathbb R^2)^{\otimes d}$ with
Euclidean tensor norm $|\cdot|$, and $Y=\mathbb R^N$ with
normalized $\ell_q$ norm. The two maps
$I_\alpha=J_\alpha^{\otimes d}$ give the same norm on $V$.
For any tensor $z$, this follows by averaging the $q$-th power
of its pairing with a product of independent rows. One row
at a time can be replaced by a uniform circle direction by
the plane identity, conditional on all other rows. In particular
$e=x(t_1)\otimes\cdots\otimes x(t_d)$ satisfies
$\|I_\alpha e\|_q^q=c^d$ for every choice of angles.

Suppose $U_\alpha:Y\to L_q$ are linear maps with the same
restriction $T=U_\alpha I_\alpha$ on $V$. We claim that if
$\|U_\alpha\|\le D$ then

\[
             \mathbb E_t\|Te\|_q^q\le c^d\rho_q^d D^q.        \tag{3}
\]

Work first at a scalar output coordinate, writing $u_\alpha$
and $s$ for the linear functionals there. This notation is
valid almost everywhere by choosing representatives on finite
bases and removing finitely many null sets. For a fixed prefix
$t_1,\ldots,t_j$, contract $u_\alpha$ in its first $j$ slots
against $J_\alpha x(t_i)$, leaving $u_{\alpha,j}$ on the
remaining slots. Contract $s$ against the corresponding
$x(t_i)$ to obtain $s_j$. Define

\[
 A_{\alpha,j}=\frac{
   \mathbb E_{r_{j+1},\ldots,r_d}
   |u_{\alpha,j}(v_\alpha(r_{j+1})\otimes\cdots\otimes v_\alpha(r_d))|^q}
 {c^j c_*^{d-j}},
 \qquad H_j=\frac{|s_j|^q}{c^j}.
\]

Here $|s_j|$ denotes the Euclidean norm of all its coefficients.
The empty product is a scalar. The ratio
$A_{\alpha,j+1}/A_{\alpha,j}$ as a function of $t_{j+1}$
lies in $\mathcal A_\alpha$ whenever the denominator is positive.
Indeed freeze the later $r$'s to get the one-slot functional $u$
of (1), and take the mixture weighted by
$\mathbb E_r|u(v_\alpha(r))|^q$. Zero weight also gives zero
numerator by (1). The ratio $H_{j+1}/H_j$ lies in $\mathcal H$
by taking the normalized Gram matrix of the two coefficient
slices of $s_j$. A zero denominator in any ratio makes the
next cost zero almost everywhere.

Apply (2) successively to the geometric mean of the three
costs, conditional on each prefix. At the end all three equal
$|s(e)|^q/c^d$. At the beginning each $A_{\alpha,0}$ integrates
over the output coordinate to at most $D^q$ by independence
and the coordinate moments of $v_\alpha$. The same bound for
$H_0$ follows by testing $T$ on a standard Gaussian in \emph{all}
$2^d$ Euclidean coordinates of $V$. Each row of $I_\alpha$
has Euclidean norm one, so the Gaussian absolute $q$-th moment
cancels on the two sides. Integrate the geometric mean using
H\"older. This proves (3) without decomposing the input or output
functionals into pure tensors.

\subsection{Finite metric witnesses}

Glue two copies of $Y$ along $I_0 V$ and $I_{\pi/(2n)} V$
by identifying corresponding points. Use the given distances
within each copy and the infimum of the sum of the two legs
through a shared point for cross distances. The common norms
agree, so excursions cannot shorten a distance, and the
identified subspaces are closed. Take a maximal separated
net of each copy's
Euclidean ball of radius $N^5$ of mesh $\eta=N^{-200}$,
including zero. The union with the inherited metric has at
most $\exp(O(N\log N))$ points by Euclidean volume comparison.

Suppose there is a noncontracting embedding into $L_q$ with
Lipschitz constant $D\le N$. In each ball round to a nearest
net point, breaking ties by a fixed order, and denote the
composed maps by $F_\alpha$. Translate their common value at
zero to zero. Within either copy, for $y,y'$ in the ball,

\[
 \|y-y'\|_q-2\eta\le\|F_\alpha(y)-F_\alpha(y')\|_q
                  \le D(\|y-y'\|_q+2\eta).
\]

At identified points the two rounded values differ by at most
$2D\eta$. The maps have norm $O(N^6)$ on these balls.

Use Euclidean orthogonal coordinates along and perpendicular
to each common subspace. Choose matching orthonormal bases
along it, possible since $I_\alpha^\top I_\alpha=(n/2)^d I$
by the second moment circle identity. Convolve in these coordinates
with products of a fixed smooth probability density supported
on $[-1,1]$, scaled to width $h=N^{-10}$ along the common
space and $\epsilon=N^{-30}$ across it. Denote the smoothed
maps by $G_\alpha$. Only the interior ball of radius $N^4$
will be needed. Convolution moves each value by at most
$D(\sqrt N h+2\eta)$.

Throughout that interior the derivative has operator norm
at most $D+o(1)$ in the normalized norm. Indeed any unit
vector for that norm has Euclidean length at most $\sqrt N$
and coordinate absolute sum at most $N$ in any orthonormal
basis. Twice differentiating the kernel gives a second
directional derivative of norm $O(N^6 N^2/\epsilon^2)$.
A difference quotient of step $N^{-90}$ has norm at most
$D(1+2\eta N^{90})$ by the additive upper estimate.
The second derivative error tends to zero uniformly.

On the common space the two tangential derivatives differ
in operator norm by at most

\[
            O\big((N/h)D(\sqrt N\epsilon+\eta)\big).
\]

Indeed convolve across the space first. At matching points
these two partial averages differ by $O(D(\sqrt N\epsilon+\eta))$.
Differentiating the remaining common kernel costs $O(N/h)$.
Correct the derivative of the second map at each base point by
adding the tangential discrepancy composed with Euclidean
orthogonal projection onto the common subspace. This projection
has norm at most $\sqrt N$ in the normalized norm. Thus the
two linear maps satisfy (3) with $D+o(1)$ and the first
restriction unchanged.

Write $g(z)=G_0(I_0z)$. For $z$ in the Euclidean coordinate
box $[-N^2,N^2]^{2^d}$ and any product direction $e$ above,
the images under $I_0$ of the segment $[z,z+e]$ lie in the
interior ball, since $2^d\le N$ and $\|I_0\|_{2\to2}\le\sqrt N$.
The same is true for the box enlarged by one on every side.
We have

\[
 \|g(z+e)-g(z)\|_q\ge c^{d/q}-2\eta-2D(\sqrt N h+2\eta)
                    \ge \tfrac12 c^{d/q}
\]

for all large $d$, as $c\ge1/n$ by testing a row direction.
Apply Jensen along each segment, then integrate over the box
and the product angles. The enlarged box has at most twice
the original volume. Using (3) pointwise there gives

\[
                 2^{-q-1}\le\rho_q^d(D+o(1))^q .
\]

This forces distortion at least $N^{\delta_q}$ for some
$\delta_q>0$ and all large $d$, including the case $D>N$
by taking $\delta_q<1$. Choose $N$ the largest power of $n$
at most $\sqrt{\log M}$. The net fits the budget for large
$M$, proving the stated conclusion. A countable counterexample
follows by joining these finite unions at their zeros with
cross-component distances given by the $\ell_q$ sum of
distances to zero. Each piece embeds by disjoint coordinate
blocks and the triangle inequality follows from Minkowski.
\end{namedproof}

\section{Keeping the loss after a change of exponent}
\label{sec:interval}

\begin{namedproof}{Theorem}{interval}{Proof}
Keep the common tensor subspace at exponent $p$ and change
the metric after taking the net.
The positive linear gluing result at $q$ therefore does not apply.

Use the finite example with exponent $p$, dimension $N=(p-1)^d$
and mesh $\eta=N^{-200}$. Raise its distances to $\theta=p/q$.
Each piece now embeds isometrically in $\ell_q$. Indeed

\[
 \int_0^\infty |e^{itx}-e^{ity}|^q\,\frac{dt}{t^{1+p}}
                  = C_{p,q}|x-y|^p,\qquad 0<C_{p,q}<\infty
\]

by scaling and $q>p>0$. Use $e^{itx}-1$ for each coordinate.
The identity with $y=0$ gives finite $q$-th moments.
Take disjoint sums over coordinates, normalizing for the old norm.
The complex plane embeds isometrically
in real $L_q$ by Gaussian projection. To get finitely many real
coordinates, normalize each scalar list of values on the finite
piece by its $\ell_q$ norm, omitting zero lists. Weight by that
norm to power $q$. This is a finite measure and the vectors of
pairwise $q$-th powers on the unit sphere form a compact set.
Its convex hull therefore contains their normalized average,
a finite convex combination. Restoring the mass gives the claim.

Suppose the powered union embeds noncontractingly into $L_q$
with distortion $D$. Write $D'=D(2\eta)^{\theta-1}$.
In the rounding and smoothing proof use $D'$ wherever an upper
Lipschitz bound was needed. Indeed for $a\ge0$,

\[
              D(a+2\eta)^\theta\le D'(a+2\eta).
\]

This also controls the discrepancy at identified points.
We can assume $D'\le N$, the other case already giving
$D\ge N^{1-200(1-\theta)}$. The lower estimate on the product
directions survives, since the original separation
$c^{d/p}-2\eta$ is at most one and its power is at least as
large. All derivatives now take values in $L_q$.

At a fixed contact point the two corrected linear maps have
images spanning a subspace $W$ of dimension $k\le 2N$.
We only need to transfer this subspace to $L_p$. Choose a
basis $w_i$ with unit norms and coefficient functionals of
norm one by maximizing absolute determinant on the unit balls.
Use probability density $\lambda=k^{-1}\sum_i |w_i|^q$
and map $w$ to $w/\lambda^{1/q}$ on its support. This preserves
its $L_q$ norm, and the new essential supremum is at most
$k\|w\|_q$ by H\"older on the coefficients. Thus

\[
 k^{1-q/p}\|w\|_q\le
 \|w/\lambda^{1/q}\|_{L_p(\lambda)}\le\|w\|_q
\]

by interpolation. The zero space needs no transfer.

The tensor inequality at exponent $p$ now gives an upper bound
$c^d\rho_p^d(2N)^{q-p}(D'+o(1))^p$ on the mean $p$-th power
of the $L_q$ norm of the derivative in product directions.
This estimate is pointwise, so no measurable choice of basis
is required. Integrating along the same segments with Jensen
at exponent $p$ yields

\[
 2^{-p-1}\le \rho_p^d(2N)^{q-p}(D'+o(1))^p .
\]

Write $\beta_p=-\log\rho_p/(p\log(p-1))>0$.
Choose $\epsilon_p$ small enough that throughout the interval

\[
        200(1-p/q)+(q-p)/p<\tfrac12\min\{1,\beta_p\}.
\]

Then $D\gtrsim_p N^{\min\{1,\beta_p\}/2}$ in both cases.
The point count is unchanged. The same joining at zero gives
a countable example for each such $q$.
\end{namedproof}

\section{Two tori with nearly equal distances}
\label{sec:torus}

How can two lists agree on distances but disagree on derivatives?
We use short edges to join corresponding points of two tori.
Distances are bounded there, so empirical averages approximate
them uniformly. Derivatives still see the full size of a random
step even when the largest coordinates are very rare.

\begin{namedproof}{Theorem}{torus}{Proof}
We first construct two matrices $I_s$ of $n$ unit rows in
$\mathbb R^k$ and a random vector $e$ of orthonormal polynomials
of degree $R$ in independent Gaussians. Each row of $I_se$
will have $q$th moment norm at least $A$. Yet for linear maps
$U_s$ of norm at most $D_0$ from normalized $\ell_q^n$ to
the same $L_q(\mu)$ we will have
\[
 \|U_1I_1e\|_q\le D_0 B+\|(U_1I_1-U_2I_2)e\|_q,
                 \qquad A/B\longrightarrow\infty.          \tag{4}
\]
These norms include the randomness in $e$. The estimate
says that two restrictions that nearly agree must lose a
factor on these steps. To prove it we correct each row by
higher degrees to make it cheap in $L_q$. Either correction
can be large by itself. The crucial fact is that the two
corrections are rarely large together, even after arbitrary
linear combinations on each list.

We start with the uniform estimate near two. Take any sequence
\[
 \theta=q-2\downarrow0,\qquad r,d\in\mathbb N,\qquad
 \theta r\to\infty,\qquad r\le\theta^{-2},\qquad R=dr .
\]
In this case $A=e^{.30\theta R}$ and $B=e^{.28\theta R}$.
There is no upper bound on the number $d$ of independent blocks.
For a fixed exponent away from two we will use $r=1$ instead
and estimate higher mixed moments. Both constructions finish
with the same passage from (4) to a finite metric.

\subsection{A cheap test and its error}

Use $C=10^{13}$, $m=\lceil\exp(C/\theta)\rceil$,
$k_s=\binom ms$.
For a sign row $y\in\{-1,1\}^m$ let
\[
 Y_s(y)=k_s^{-1/2}(y_A)_{|A|=s},\quad
 y_A=\prod_{i\in A} y_i,\quad
 P_{s,y}(X)=k_s^{-1/2}\sum_{|A|=s}y_A\prod_{i\in A}X_i
\]
for a standard Gaussian vector $X$ of dimension $m$. Put
$t=\lfloor r+.001\theta r\rfloor$. Uniformly in $y$,
\[
 \|P_{r,y}\|_q\ge e^{.30\theta r},\qquad
 P_{r,y}=B_y+\sum_{t<j\le 2r} b_j P_{j,y},\qquad
 \|B_y\|_q+|b|_2\le e^{.27\theta r}.                    \tag{T1}
\]

Here and below $\|\cdot\|_q$ on random variables uses probability
measure. The same real coefficients $b_j$ work for every row.

To prove this, write $H_j$ for the probabilists' Hermite polynomial
normalized in Gaussian second norm. Its generating function is
$\sum H_j(z)u^j/\sqrt{j!}=\exp(uz-u^2/2)$.
For $Z=m^{-1/2}y\cdot X$, the Gaussian second norm of
$H_j(Z)-P_{j,y}$ is $O(j/\sqrt m)$ for $j\le 2r$. Indeed, the
projection onto the squarefree part is
$\sqrt{j! k_j/m^j}\,P_{j,y}$, and one minus this squared coefficient
is at most $\binom j2/m$ by the union bound.

We use the bound $\|f\|_{2h}\le (2h-1)^{s/2}\|f\|_2$ for polynomials
of degree at most $s$ in independent signs or Gaussians, for integers
$h\ge1$. For signs, split off the last variable with coefficients $A,B$.
The binomial expansion gives
$\mathbb E_\epsilon |A+\epsilon B|^{2h}\le(A^2+(2h-1)B^2)^h$
by comparing even coefficients. Apply the triangle inequality in $L_h$
and induct on the number of variables, using degree $s-1$ for $B$.
Normalized sums of disjoint blocks of signs converge in every fixed
moment to independent Gaussians. This gives the Gaussian case.
In particular interpolation between two and four costs at most
$3^{s\theta/q}$ in passing to $q$. Thus the replacement by
squarefree terms above costs at most $O(r/\sqrt m)e^{2\theta r}$
in $L_q$, exponentially small in $1/\theta$.

Under the probability measure $H_r^2\,d\gamma$ for standard Gaussian
measure $\gamma$, the second and fourth moments of $Z$ are
$2r+1$ and $6r^2+6r+3$ by the three-term recurrence. Its eighth moment
is $O(r^4)$ by four applications of
$z H_j=\sqrt{j+1} H_{j+1}+\sqrt j H_{j-1}$.
Thus $Z^2\ge 2.6r$ has probability bounded below under that measure.
Indeed $\mathbb E(Z^4-2.6rZ^2)\gtrsim r^2$, so use Cauchy-Schwarz
on the positive part. The same event has original probability
at most $2e^{-1.3r}$. H\"older gives
$\|H_r\|_q\gtrsim \exp(1.3\theta r/(2q))$,
proving the first bound of (T1) after replacement.

Set $\sigma^2=q/(2(q-1))$. Define a polynomial $F$ of degree at most
$t$ by its Gaussian inner products
$F_j=\langle H_r,H_j(\cdot/\sigma)\rangle_{L_2(\gamma)}$ for
$j\le t$. Put
\[
 B(z)=\sigma^{-1}\exp((1-\sigma^{-2})z^2/2) F(z/\sigma).
\]

By substitution, $\langle B,Q\rangle=\langle F,Q(\sigma\,\cdot)\rangle
=\langle H_r,Q\rangle$ for every polynomial of degree at most $t$.
Expansion of the generating function gives zero coefficients $F_j$
except for
\[
 F_{r+2l}=\sigma^{-r}\sqrt{(r+2l)!/r!}\,
             \frac{((\sigma^{-2}-1)/2)^l}{l!}.
\]

Since $0\le l\le .0005\theta r$, these sum in absolute value
to at most $e^{.26\theta r}$. Indeed
$-\log\sigma=(1/4+o(1))\theta$, and the remaining factor is at most
$(e\theta r/l)^l$ for $l>0$, contributing at most
$.0005\log(2000e)\theta r$ in the logarithm. Counting the terms
costs $o(\theta r)$.

Substitution in the $q$-moment gives
\[
 \|B\|_q^q=\frac{\sigma^{1-q}}{\sqrt{2\pi}}
             \int_{\mathbb R}|F(x)e^{-x^2/4}|^q\,dx .
\]

For $g=F e^{-x^2/4}$ the recurrence and
$H_j'=\sqrt j H_{j-1}$ give $\|g'\|_2\lesssim\sqrt{t+1}\|g\|_2$
in Lebesgue measure. Use $\|g\|_\infty^2\le 2\|g\|_2\|g'\|_2$
to bound $\|B\|_q\le e^{(.26+o(1))\theta r}$.

The coefficients $\langle B,H_j\rangle$ with $j>2r$ have negligible
total $L_q$ contribution. Each is a sum of $F_i$ times
$\sigma^i\sqrt{j!/i!}((\sigma^2-1)/2)^l/l!$, where $i+2l=j$,
$i\le t$ and $l\ge j/6$. The multipliers are bounded by
$(10\theta)^l$ for small $\theta$. Even after multiplication by
$3^{j/2}$ this tail sums to $o(1)$. Gaussian polynomials are complete
in second norm, so we have the $L_q$ expansion as well.
Take $b_j=-\langle B,H_j\rangle$ for $t<j\le 2r$.
Their second norm is at most $\|B\|_q$. Replacing the polynomials
by squarefree terms costs $o(1)$ in total by the preceding estimate,
since $\theta r\le1/\theta$. This proves (T1).

\subsection{Independent blocks}

Use $d$ independent blocks of signs and Gaussians with $m$ positions
in each. Extend the symbols $Y_s,P_{s,y},k_s$ to a multi-index
$s\in\{0,\ldots,2r\}^d$ by taking the tensor product, ordinary product
of the polynomials and product of the dimensions, respectively. Here $y$
denotes a full sign row. Put $|s|=\sum s_i$, $a_*=(r,\ldots,r)$,
$k=k_{a_*}$ and $n=\lceil k e^{100qR}\rceil$. There is a decomposition
\[
 \|P_{a_*,y}\|_q\ge e^{.30\theta R},\qquad
 P_{a_*,y}=C_y+\sum_{j\in\mathcal J} c_j P_{j,y},\qquad
 \|C_y\|_q+|c|_2\le e^{.271\theta R},                       \tag{T1a}
\]
where $j\ge a_*$ coordinatewise and $|j|\ge R+10^{-6}\theta R$
for every $j\in\mathcal J$.

Indeed, multiply (T1) over the blocks. Use in $C_y$ the terms where
at most $.001d$ blocks use the sum in (T1). In each such block
$\|P_{r,y}-B_y\|_q\le e^{.60\theta r}$ by the polynomial bound
and (T1). Thus $\|C_y\|_q\le2^d e^{.2704\theta R}$. In the remaining
terms replace each $B_y$ by $P_{r,y}$ minus the sum in (T1).
Every resulting term meets the stated degree restrictions, since
each changed block already contributes more than $.001\theta r$
extra degrees. The second norm of the coefficient vector for a
fixed subset chosen in the initial expansion is bounded
after replacement by $(1+|b|_2)^d$ by taking tensor products.
Sum over the at most $2^d$ subsets, using $d=o(\theta R)$.
This proves (T1a).

\subsection{Sampling the rows}

Take two independent lists of $n$ independent uniform sign rows.
Let $Y_s$ be the $2n$ by $k_s$ matrix on the combined list. Write
$L=\log(2n)=(C+o(1))R/\theta$. We record simultaneous bounds of
probability tending to one. The symbol $o(R)$ below is uniform over
all degrees in use. The elementary estimates
\[
 \log k_s=|s|\log m+O(|s|\log(2r)),\quad
 \log(k_{a_*+a}/k)=|a|\big(\log m+O(\log(2r))\big)
\]
hold by taking products for all multi-indices in range with nonnegative
increments. In particular $\log(k_j/(2n))\ge 900000R$ for $j\in\mathcal J$.
The number of multi-indices is at most $(2r+1)^d=e^{o(R)}$.

First, for every nonzero $s$,
\[
 \|Y_s\|^2\le O(L)(1+2n/k_s)                                  \tag{T2}
\]
in Euclidean operator norm. For every $s$ with $\log(k_s/(2n))\ge 450000R$, also
\[
 \|Y_sY_s^\top-I\|\le e^{-100R}.                             \tag{T3}
\]

The latter holds even after deleting any at most $4r$ of the $m$
sign positions in each block, forming level $s$ on the remaining positions and
normalizing by the new dimension. For all nonzero $s$ and all such deletions,
inner products of distinct rows are bounded in absolute value by
\[
 \tau_s=(1000L/|s|)^{|s|/2}/\sqrt{k_s}.                            \tag{T4}
\]

Indeed the dimension after deletion is at least $e^{-O(r|s|/m)}k_s$. Apply the
polynomial moment bound with $h=\lceil 50L/|s|\rceil$ to the product
of the two independent sign rows evaluated at level $s$. The probability per pair is at most
$(.12)^{h|s|}\le e^{-80L}$ by Markov's inequality. There
are at most $e^{6L}$ choices of deletion and degree.

Here is a trace proof for (T2) and (T3). Denote the dimension in use
by $k'$ and expand the trace of a power of the row Gram matrix.
A closed walk of length $p$ on $v$ distinct labels contributes at
most $(k')^{1-v}$ in expectation. In the character expansion
each edge has a set with block sizes $s$ as index. At each vertex their
symmetric difference must vanish. After choosing the indices outside
a spanning tree the rest are forced by leaf elimination. This includes
loops and repeated edges. There are at most $p^p$ walk patterns and
$(2n)^v$ labelings per pattern. For (T2) use
$p=\lceil 2L\rceil$ and Markov's inequality, bounding the trace
expectation by $p^p(2n)\max(1,2n/k_s)^p$.

For (T3) subtract the identity and take the even integer
$p=2\lceil 10^{10}/\theta\rceil$. Loops now give zero. If $v\ge p/8$,
the total per pattern is at most
$2n(2n/k')^{v-1}$, where $\log(k'/(2n))\ge 400000R$.
If $v<p/8$, use H\"older on the $p$ inner products. The bound per
pattern becomes $(2n)^{p/8}((p-1)^{|s|}/k')^{p/2}$ by the same
polynomial moment estimate. Here $|s|\log p=o(L)$ and
$\log k'\ge L$. Both bounds are at most
$e^{-100Rp-9L-p\log p}$ for all sufficiently small $\theta$.
Markov's inequality and the count of patterns and deletions give (T3).

We also need two bounds for the decreasing rearrangement $z_l^*$ of
the absolute coordinates of $Y_s u$, simultaneously for every
unit vector $u$. They are
\[
 z_l^*\lesssim l^{-1/2}+\tau_s,\qquad
 (z_l^*)^2\lesssim 3^{|s|}(2n/l)^{1/2}/k_s
     \quad\text{if } l\ge 1000 k_s L.                       \tag{T5}
\]

To prove the first, let $A_h$ be the largest operator norm of a
submatrix on at most $h$ rows. For any unit vector $v$ supported
on at most $h$ labels, all but at most $\lfloor h/4\rfloor$
of the rows outside its support have inner product with $Y_s^\top v$
bounded by $2\tau_s A_h$. To see this, first use a net of mesh
$(2n)^{-4}$ in each support's unit sphere. Conditional on those
rows, the exceptional probability at threshold $\tau_s A_h$
is bounded by using $\tau_s|Y_s^\top v|_2$ instead. At that
threshold the probability per row is at most $e^{-80L}$ by the
moment argument for (T4), independently for the outside rows.
For the union bound there are at most $e^{7hL}$ net and support
choices, and at most $(2n)^{\lfloor h/4\rfloor+1}$ choices of a
set of exceptions of the forbidden size. The resulting sum over
$h,s$ tends to zero. Net extension costs at most $(2n)^{-4} A_h$
when working within the chosen support, which is below $\tau_s A_h$.

For disjointly supported unit vectors $v,w$, each on at most $h$
labels, bound the pairing of their two images under $Y_s^\top$.
Restrict $w$ to the exceptional coordinates, paying at most
$2\sqrt h\,\tau_s A_h$. Then use the same assertion with that
restriction in place of $v$, after normalizing, to restrict $v$
at the same price. Iterate at quarter sizes. The resulting pairing
is $O(\sqrt h\,\tau_s A_h)$. Randomly splitting the support of a
single unit vector into two parts with independent fair bits shows
$A_h^2\le1+O(\sqrt h\,\tau_s A_h)$, since the expected cross pairing
is one quarter of the off-diagonal sum. The first estimate follows
by taking the $l$ largest coordinates.

For the second estimate use a net of the same mesh in the sphere
of dimension $k_s$. For a fixed vector the fourth moment bound
gives probability at most $l/(100\cdot 2n)$ for one coordinate
to exceed a sufficiently large constant times
$3^{|s|/2}(2n/l)^{1/4}/\sqrt{k_s}$. A union bound over sets of $l$
rows followed by one over at most $e^{6k_s L}$ net points proves
the claim. The net error is smaller than the threshold in this range.

\subsection{The mixed fourth moment}

For a vector $u$ of weights on the first list let
$P_j[u]=\sum_a u_a P_{j,y_a}$ and use the same notation for weights
$v$ on the second list. For $j,h\in\mathcal J$ we claim
\[
 \|P_j[u]\|_2\le 2|u|_2,\qquad
 \|P_j[u]P_h[v]\|_2\le e^{.005 R}|u|_2|v|_2 .              \tag{T6}
\]

The first estimate follows by orthogonality and (T3).
To prove the second, represent $P_j[u]$ by a coefficient
tensor $T$ of order $j$ symmetric separately in each block, in the convention
$P_j[u]=\langle T,X^{\otimes j}\rangle/\sqrt{j!}$.
Here tensor powers, factorials and binomial coefficients of multi-indices
are products over blocks, and $m$ in a binomial coefficient
denotes the constant multi-index. Inequalities and set sizes
for those indices are interpreted blockwise.
The tensor has zero entries on repeated indices. For the single row $y$
each ordered entry with distinct index set $A$ is
$y_A/\sqrt{j! k_j}$. Thus the Euclidean tensor norm equals the
Gaussian second norm. Let $S$ be the corresponding tensor for
$P_h[v]$. Take unit weight vectors throughout. For
$i\le\min(j,h)$ with $|i|\ge10^{-6}R$, we show that contracting $i$ indices
between $T$ and $S$ gives a tensor of norm at most $e^{-20R}$.

In the flattening with $i$ input indices and $a=j-i$ output indices,
use normalized symmetric sums of permutations of each distinct
index set as basis vectors. The single-row matrix has entries on
disjoint sets $A,I$ given by
$y_A y_I/\sqrt{k_a\binom{m-a}i}$, and zero otherwise. Use
$Y_0=1$ on each row. Thus in the contraction, for fixed output
sets $A,B$ of sizes $a,j'=h-i$, we pair the two weighted row
sums on level $i$ with $A\cup B$ deleted. The weights absorb
the signs $y_A$ and $y_B$. With normalized rows on the remaining
positions, the multiplier is at most $(k_a k_{j'})^{-1/2}$.
For $\log(k_i/(2n))\ge450000R$, (T3) bounds the pairing by $e^{-100R}$
because the two lists are disjoint in the labeling. Squaring and
summing proves the assertion in that case.

Otherwise $\log k_a$ and $\log k_{j'}$ are at least $450000R$
since $k_a k_i\ge k_j$ and $k_{j'} k_i\ge k_h$. Split each weight vector at absolute value
$e^{-100R}$. Each large part has first norm at most $e^{100R}$.
For the contraction of the two large parts use (T4) in place of
(T3). Since $|i|\ge10^{-6}R$ we have $e^{200R}\tau_i\le e^{-100R}$.

For every small part $w$ we show that its flattened tensor has
operator norm at most $e^{-40R}$. This suffices by the first
estimate of (T6), since a matrix product's Euclidean entry norm is
bounded by one operator norm times the other Euclidean entry norm.
Up to the normalization factor $\sqrt{k_i/\binom{m-a}i}\le e^{O(rR/m)}$
the flattening is
\[
             Y_a^\top \operatorname{diag}(w)Y_i
\]
with entries on overlapping sets erased. This erasure costs
at most $2^{|j|/2}$ in operator norm. Indeed the mask is
$\sum_{W\subseteq A\cap I}(-1)^{|W|}$. Test the masked matrix on
two unit vectors, restrict them respectively to sets containing $W$,
and sum the resulting bounds by Cauchy-Schwarz. The two sums of
squared norms count $2^{|a|}$ and $2^{|i|}$ copies. The same reasoning
works for the other tensor.

It remains to bound the unmasked norm by $e^{-50R}$.
Call the two indices $a,i$ by $s,l$ with $k_s\ge k_l$.
Here $s+l=j$, $\log k_l\ge400000R$ for small enough $\theta$ and
$\log(k_j/(2n))\ge 900000R$. Test on arbitrary unit vectors
with corresponding absolute coordinate lists $p,z$ at levels $s,l$.
Set $J=\lceil e^{150R}\rceil$ and $H=\log(1/\theta)$.
Both $\tau$'s are at most $e^{-200R}$ by (T4)'s formula.
Indeed $|s|,|l|\gtrsim\theta R$, so the logarithms of
$1000L/|s|$ and $1000L/|l|$ are at most $4H$ eventually.
On the union of the top $J$ positions of the two lists, the sum
of products $p_bz_b$ is at most $O(1+R)$ by Cauchy-Schwarz.
Indeed the squared second norm of either list on any $2J$ positions
is $O(1+R)$ by (T5). Thus this union costs $O((1+R)e^{-100R})$
against the maximum weight. Elsewhere apply Cauchy-Schwarz against $w$.
It is enough to bound the sum of products $p_b^2 z_b^2$ on the
remainder by $e^{-120R}$. By the rearrangement inequality we
can bound this by the sum on ranks $b>J$ of the two lists
separately sorted in decreasing order.

If $|l|\le R/H$, use the first part of (T5) for $z$.
  The terms from $1/b$ on ranks $b>J$ cost
  $O(1/J+L\tau_s^2)$ by the same estimate for $p$.
  The remaining cost is $O(\tau_l^2 L(1+2n/k_s))$ by (T2).
  This is at most $e^{-200R}$. Indeed $\log(1000L/|l|)\le4H$ eventually,
  $k_l k_s\ge k_j$, and $\log k_l\ge 400000R$.
If $|l|>R/H$, use the first part of (T5) for both lists up to
  rank $J_0=\lceil1000 k_s L\rceil$. The cost is
\[
 O\left(J^{-1}+L(\tau_s^2+\tau_l^2)+J_0\tau_s^2\tau_l^2\right).
\]

  In the last term the logarithm is bounded above by
  $O(RH)-\log k_l\le -200R$, since
  $\log k_l\gtrsim R/(\theta H)$. Beyond $J_0$ the second part
  of (T5) bounds the sum by $O(3^{|j|}(2n)L/(k_s k_l))\le e^{-200R}$.

These estimates prove the unmasked bound
and finish the contraction estimate.

For completeness, expand $\mathbb E P_j[u]^2P_h[v]^2$ by the
Gaussian pairing formula, obtained by expanding the Gaussian
moment generating function. Pairings inside one tensor vanish.
For the two copies of $T$ and the two copies of $S$, the multi-indices counting
edges across the two types form the matrix
$\left(\begin{smallmatrix}b&c\\c&b\end{smallmatrix}\right)$,
with $b+c\le\min(j,h)$ by the degree constraints. The coefficient
after dividing by $j! h!$ is
$\binom j{b+c}\binom h{b+c}\binom{b+c}b^2$
by counting choices and bijections.
If $\max(|b|,|c|)\ge10^{-6}R$, contract the two disjoint pairs
with this multiplicity first. The remaining pairing is an inner
product up to a permutation, bounded by $e^{-40R}$. The total
of all coefficients is at most $3^{|j|+|h|}$, by summing products
of two trinomial coefficients. Otherwise bound the pairing
by $16$ using the same contraction and Cauchy-Schwarz.
For $|b+c|\le 2\cdot10^{-6}R$ the coefficients sum to at most
$e^{.001R}$ for all large $R$. Indeed each is bounded by
$\binom{2R}{|b+c|}^2 4^{|b+c|}$ and the number of multi-index
pairs is $e^{o(R)}$. This proves (T6).

\subsection{Comparing the derivatives}

For either list, let $I_s$ for $s=1,2$ denote the $n$ by $k$
matrix of its level-$a_*$ rows. Take linear maps
$U_s:\ell_q^n\to L_q(\mu)$ with norms at most $D_0$, using
normalized counting measure on the input. Write
$e=(\prod_{i\in A}X_i)_{A}$
with $A$ ranging over sets of size $r$ in each block.
We claim the estimate
\[
 \|U_1 I_1 e\|_{L_q(X,\mu)}
 \ \le\ D_0 e^{.28\theta R}
       +\|(U_1I_1-U_2I_2)e\|_{L_q(X,\mu)}.                 \tag{T7}
\]

At each output coordinate $\omega$ take the rows $u,v$ of $U_1,U_2$,
respectively. Testing on a standard Gaussian vector in $\mathbb R^n$
shows that the $L_q(\mu)$ norms of $|u|_2,|v|_2$ are at most $D_0$.
The two outputs decompose by (T1a) into cheap terms with joint
$L_q$ norms at most $D_0e^{.271\theta R}$ and residuals
$R_1=\sum c_jP_j[u]$, $R_2=\sum c_jP_j[v]$. At each $\omega$,
\[
 \|R_1 R_2\|_{L_1(X)}\le 4|c|_2^2 |u|_2|v|_2,\qquad
 \|R_1 R_2\|_{L_2(X)}\le |\mathcal J| e^{.005R}|c|_2^2 |u|_2|v|_2
\]
by orthogonality in the first bound and (T6) in both. Interpolating
with weight $2\theta/q$ on the second bound,
using $|\mathcal J|=e^{o(R)}$, taking square roots
and integrating in $\omega$ gives
$\|\sqrt{|R_1R_2|}\|_{L_q(X,\mu)}\le D_0 e^{.275\theta R}$.
Pointwise, the smaller absolute output is bounded by the sum of
the absolute cheap terms and this geometric mean. Adding the absolute
output difference gives (T7), since $\theta R\to\infty$.

\subsection{A fixed exponent above two}

Now fix $2<q<\infty$. The gain per block can be constant,
so we can use degrees one and three. To control the two
errors together, take an even moment strictly below $q$.

Put $p=2\lceil q/4\rceil$ and $a_v=(\mathbb E|Z|^v)^{1/v}$ for a
standard Gaussian $Z$. Then $q/2\le p<q$ and $a_p<a_q$.
Use $d$ blocks of $m$ signs and Gaussians, with $d,m\to\infty$
and $\log m\le d$. Write $\mathbf 1=(1,\ldots,1)$, $k=m^d$,
$T=10^4(q+1)^2$ and $n=\lceil k e^{100qTd}\rceil$.
Use the same $P_{j,y},Y_j,k_j$ with $0\le j_i\le3$.
In a single block $P_{1,y}$ is standard Gaussian and
\[
 \mathbb E |P_{1,y}|^{q-2}P_{1,y} P_{3,y}
  =\sqrt{6\binom m3/m^3}\,(q-2)a_q^q/\sqrt6 .
\]
Indeed the conditional mean of $P_{3,y}$ given $P_{1,y}$ is the
multiple $\sqrt{6\binom m3/m^3}$ of $H_3(P_{1,y})$ by expanding
the Gaussian exponential, and $a_{q+2}^{q+2}=(q+1)a_q^q$ by
integration by parts. Thus for any sufficiently small fixed
$\beta>0$ there exists $a'<a_q$ with
$\|P_{1,y}-\beta P_{3,y}\|_q\le a'$ uniformly for large $m$.
The derivative of the $q$th power at zero is uniformly negative,
and its second derivative is bounded on $[0,1]$ by H\"older and
the fixed degree moment estimate.

Expand $P_{\mathbf 1,y}$ as the product of the sums
$(P_{1,y}-\beta P_{3,y})+\beta P_{3,y}$ on the blocks.
Include in $C_y$ the terms using the second summand on at most
$\delta d$ blocks. For small enough $\delta>0$ there exists
$a''<a_q$ with $\|C_y\|_q\le (a'')^d$ for all sufficiently large
$d$. Indeed the norm is at most
\[
 (a')^d\sum_{h\le\delta d}\binom dh
          (\beta\|P_{3,y}\|_q/a')^h ,
\]
and the logarithm of the sum divided by $d$ tends uniformly to
zero as $\delta\downarrow0$ and $d\to\infty$, by the binomial bound.
In the remaining terms expand all factors. We have
\[
 P_{\mathbf 1,y}=C_y+\sum_{j\in\mathcal J} c_j P_{j,y},
 \qquad j\in\{1,3\}^d,\qquad \nu(j):=\#\{i:j_i=3\}>\delta d .
\]
For every $B\ge1$ the weighted coefficient sum satisfies
\[
                   \sum_j |c_j| B^{\nu(j)}\le(1+2\beta B)^d.       \tag{T8}
\]
Each block has one source of degree one and two of degree three.

\subsection{Mixed moments of arbitrary order}

Fix a small $\varepsilon>0$. The two lists can be chosen so that
every coefficient tensor on either list at any level
$j\in\mathcal J$ from a unit weight vector has Euclidean norm at
most two. Further, for any $j,h\in\mathcal J$, contracting
$i\le\min(j,h)$ indices between two such tensors from opposite
lists, with $|i|\ge\varepsilon d$, gives a tensor of norm at most
$e^{-Ad}$, where $A$ is an arbitrarily large fixed constant.

Here are the details of the parameters in the preceding proof.
Use $L=\log(2n)=(1+o(1))d\log m$, so $\log L=o(d)$, and
$\log k_s=|s|\log m+O(d)$. Up to six deletions per block change
the latter logarithm by $O(d/m)$. In (T3) use every level $s$ with
$|s|\ge(1+\delta)d$ and error $e^{-2Ad}$.
Indeed $\log(k'/(2n))\ge\delta L/2$ after deletions. Take an
even trace power $P\ge10^4/\delta$. Each pattern with $v\ge P/8$
vertices costs at most $2n(2n/k')^{v-1}$, and for $v<P/8$ at most
$(2n)^{P/8}((P-1)^{|s|}/k')^{P/2}$. Both are at most
$e^{-20L-2AdP}$ for large $m,d$, absorbing the fixed pattern count
and at most $e^{8L}$ choices of levels and deletions.
The proofs of (T4) and the first estimate of (T5) are unchanged,
since there are at most $4^d$ levels and $k_s\le(2n)^3$.
For every $|s|\ge c d$ with $c>0$ fixed they give
\[
            \log\tau_s^2=-|s|\log m+O_c(d\log\log m).
\]

Apply (T3) directly to the contraction when $|i|\ge(1+\delta)d$.
Otherwise each of $j-i,h-i$ has total degree at least $\delta d$.
Use the large and small weight split as before, now at
$e^{-10(A+1)d}$. For two large parts use (T4), which gives
$e^{20(A+1)d}\tau_i\le e^{-2Ad}$ for large $m$.
For a small part use the same flattened matrix, with levels
$s,l$ equal to $i,j-i$ or $i,h-i$. Its normalization and mask
cost at most $e^{2d}$ together for large $m$. On the largest
$J=\lceil e^{12(A+1)d}\rceil$ coordinates of either test vector's
image the unmasked pairing costs
$O_A((1+d)e^{-10(A+1)d})$ as before. Off this union the sum of
squared products is at most
\[
 C(J^{-1}+L(\tau_s^2+\tau_l^2)+2n\tau_s^2\tau_l^2)
 \ \le\ e^{-10(A+1)d}
\]
by rearrangement and (T5), since $|s|+|l|\ge(1+2\delta)d$ and
each total degree is at least $\min(\varepsilon,\delta)d$.
Cauchy-Schwarz and the Euclidean norm bound now prove the claim.
All of these sampling requirements hold with probability tending
to one.

Let $B=(6p-1)!!$ be the number of pairings of $6p$ labeled positions,
and take $A>10+\log B$. For every $\xi>0$ we can choose
$\varepsilon>0$ small enough to obtain
\[
 \|P_j[u]P_h[v]\|_p
 \le a_p^{2d} e^{\xi d} B^{\nu(j)+\nu(h)} |u|_2 |v|_2.              \tag{T9}
\]
To see the bound use unit weights and the Gaussian pairing formula
on $p$ copies of each tensor. There are at most $B^d$ diagrams,
and the factorial normalizations are at most one. In any diagram
where one pair of opposite copies shares at least $\varepsilon d$
edges, contract all edges of that pair first. The resulting scalar
has absolute value at most $2^{2p-2}e^{-Ad}$. Indeed internal
loops vanish before contraction and the new vertex has no loop.
The absolute value of a contraction on a loopless graph is at most
the product of the Euclidean tensor norms. Eliminate one edge
variable at a time by Cauchy-Schwarz in its two endpoint factors,
replacing each factor by its second norm in that variable.

The remaining diagrams have edges between opposite lists in at
most $p^2\varepsilon d$ blocks. Away from these blocks and those
with a degree three, the choices per block number
$((p-1)!!)^2=a_p^{2p}$. Thus the total absolute contribution from
these diagrams is at most
\[
 2^{2p} a_p^{2pd} B^{\nu(j)+\nu(h)}
 \sum_{\ell\le p^2\varepsilon d}\binom d\ell B^\ell .
\]
For small fixed $\varepsilon$ this proves (T9) for large $d$.

Choose $\xi>0$ and then $\beta>0$ sufficiently small that
$a_p e^{\xi/2}(1+2\beta B)<a_q$. Only then choose $\delta$ for the
cheap terms and the sampling parameters. The earlier derivative
comparison applies with the following changes. At each output
coordinate, write $R_1,R_2$ for the residuals with coefficients
$c_j$ and weights $u,v$. By $q/2\le p$, (T8), (T9) and the triangle
inequality,
\[
 \|\sqrt{|R_1R_2|}\|_{L_q(X)}
 \le \|R_1R_2\|_{L_p(X)}^{1/2}
 \le [a_p e^{\xi/2}(1+2\beta B)]^d\sqrt{|u|_2|v|_2}.
\]
After integration the two cheap terms cost at most $2D_0(a'')^d$.
Thus for some $1<a<a_q$ and large $d$, with the level-$\mathbf1$
matrices $I_1,I_2$ and step vector $e$ of all products of one
Gaussian from each block,
\[
 \|U_1 I_1 e\|_{L_q(X,\mu)}
 \le D_0 a^d +\|(U_1I_1-U_2I_2)e\|_{L_q(X,\mu)} .
\]

\subsection{From linear maps to finite metrics}

In (4) use $R=dr$ and $T=1$ for the construction near two.
At a fixed exponent take $R=d$, $T=10^4(q+1)^2$, $A=a_q^d$
and $B=a^d$. In both cases $1\le B<A$, $A/B\to\infty$,
$n=\lceil k e^{100qTR}\rceil$, and for every $w\in\mathbb R^k$,
\[
 \|\langle w,e\rangle\|_{2q}\le e^{TR}|w|_2 .
\]
Indeed use the polynomial moment estimate with $h=\lceil q\rceil$.

Use two copies of the $n$-torus with normalized $\ell_q$ sum of
circle chords as metric. Every finite subset embeds isometrically
in $\ell_q$. Each plane embeds isometrically in Gaussian $L_q$ after
scaling. For a finite list of values, normalize the vector of scalar
coordinates at each sample point to unit $\ell_q$ norm and weight by
its original norm to power $q$, discarding zero lists. The resulting
integral of pairwise $q$-powers is a finite conic combination by
compactness of the unit sphere and finite-dimensional convexity.

Write $Y$ for a random row at the starting level, so $\sqrt k\,Y$
has sign entries. For $f(x)=|e^{ix}-1|^q$ require that in each list
\[
 \sup_{z\in\mathbb R^k}\left|
 \frac1n\sum_{a=1}^n f(\sqrt k\,(I_sz)_a)
        -\mathbb E f(\sqrt k\,Y\cdot z)\right|\le e^{-36qTR}.    \tag{T10}
\]
This event also has probability tending to one. Indeed the
arguments are periodic in each coordinate with period $2\pi$
and $f$ is bounded and Lipschitz with constants bounded on
compact exponent ranges. A mesh of $k^{-2}e^{-40qTR}$ on the
coordinate circles suffices. Its log cardinality is
$O(k(\log k+qTR))$. The bounded independent sample tail at
half the tolerance is $2\exp(-\Omega_q(ne^{-72qTR}))$,
sufficient since $\log k=O(R^2)$ along the sequences in use.

Take $z$ on the torus of periods $2\pi\sqrt k$ and join the two
points $\Phi_s(z)=I_s z\bmod 2\pi$ by an edge of length
$\Delta=(2e^{-36qTR})^{1/q}\le e^{-11TR}$. Applying (T10)
to differences shows that the two matched distances differ
by at most $\Delta$. Thus a pair of crossings cannot shorten
a path, so the path metric preserves both original metrics.
Keep only the grids with $\lceil 2\pi n^{20}\rceil$ equally
spaced sites per coordinate on both sides. The number of
points is $\exp(O(n\log n))$.

Suppose a noncontracting embedding of the grids has Lipschitz
constant $D\le(A/B)^{1/2}\le e^{TR/2}$. Extend by nearest
grid rounding and smooth in each copy by a product of smooth
probability kernels supported in $[-n^{-2},n^{-2}]$, obtained
by scaling one fixed kernel. Denote the maps by $F_s$.
This costs $O(Dn^{-2})$ in values and the derivatives have
norm at most $2D$ on normalized $\ell_q^n$. Indeed the original
values can be centered to norm $O(D)$. The second directional
derivative of the kernel in a unit direction costs $O(n^6)$
in first norm, since the coordinate absolute sum is at most $n$.
Compare with a difference quotient of step $n^{-10}$, which has
norm at most $D(1+2n^{-10})$ by rounding and the chord bound.
Its error is $O(Dn^{-4})$.

Now let $g_s(z)=\mathbb E F_s(\Phi_s(z+\eta G))$ with $G$ a standard
Gaussian in $\mathbb R^k$ and $\eta=e^{-7TR}$. This moves values by
$O_q(D\eta)$ by the row lengths. At each point $Dg_s=U_s I_s$
with $U_s$ averaged ambient derivatives of norms at most $2D$.
The scalar rows of $Dg_1-Dg_2$ have Euclidean lengths bounded
in $L_q(\mu)$ by $O_q(D(\Delta+n^{-2})/\eta)$. Indeed differentiation
of the Gaussian kernel gives the correlations of the matched
difference with the coordinates of $G$, divided by $\eta$.
Use Bessel's inequality, $q\ge2$ and the matched value bound
before Gaussian smoothing. All differentiations can be done in
the span of the finitely many original values. Testing on $e$
costs at most $e^{TR}$, giving an error $o(1)$. Thus by (4)
\[
             \|Dg_1(z)e\|_{L_q(X,\mu)}\le 3DB.
\]

Take a step $\tau e$ with $\tau=e^{-5TR}$. Its original chord
displacement has $q$th moment norm at least $c\tau A$,
since $|e^{ix}-1|\ge 2|x|/\pi$ on $|x|\le1$. The discarded
$q$th moment on each row before scaling is at most
$\tau^q e^{2qTR}=o(1)$. By noncontraction, rounding and
smoothing, the displacement of $g_1$ has at least this lower
bound less $O_q(D(\eta+n^{-2}))$. Average the starting point
uniformly and independently of $e$. Translation along the step
preserves this independence and uniformity. Integration of the
derivative and Minkowski's inequality bound the same moment
norm by $3\tau DB$, impossible as $A/B\to\infty$.

\paragraph{The point budget.}
For fixed $q$ the proof works along every sequence
$m,d\to\infty$ with $\log m\le d$. Thus it works for all
$m,d$ above a threshold depending only on $q$ subject to
that inequality, since otherwise we could choose a sequence
of failures. Fix one such $m$. Then $\log n=O_q(d)$.
Choosing $d$ the integer part of a sufficiently small multiple
of $\log\log M$ gives the claimed power of $\log M$. All choices
can be uniform on each compact subinterval of $(2,3]$. Indeed
$p=2$, $a_q-a_p$ and the magnitude of the cubic derivative
are bounded below there, and the moment bounds are uniform.

Near two the grids have at most $\exp(\exp(C_0 R/\theta))$
points for an absolute $C_0$, and the loss is at least
$\exp(.01\theta R)$. Hence for absolute $c,\theta_0>0$,
\[
 \log U_q(M)\ge c\theta^2\log\log M-1
      \qquad(0<\theta<\theta_0,\ M\ge4).
\]
Otherwise choose failures with $c,\theta\to0$. Since $U_q(M)\ge1$,
we have $\theta^2\log\log M\to\infty$. Set
$W=\theta\log\log M/(2C_0)$, $r=\lfloor\min(\theta^{-2},W)\rfloor$
and $d=\lfloor W/r\rfloor$. Then $W/2\le R\le W$ and
$\theta r\to\infty$, contradicting the grid bound.

To absorb the
absolute prefactor for $2\le q\le3$ and cover every $M\ge4$,
also consider the four-cycle with unit edges as a union of
opposite edges. For a noncontracting map with cyclic values
$a_1,\ldots,a_4$ set $u=(a_1-a_3)/2$, $v=(a_2-a_4)/2$.
Both norms are at least one while $\|u\pm v\|_q\le D$.
The scalar midpoint inequality gives
$2\le\|u\|_q^q+\|v\|_q^q\le D^q$. Taking the better of the
two examples gives the stated uniform lower bound on $\log U_q(M)$.

To obtain one countable example for each fixed $q>2$,
keep the components disjoint. Assign each component radius equal
to its diameter and use the $\ell_q$ sum of the two radii for
cross-component distances. The triangle inequality is immediate.
On each side independently put the component embeddings in
disjoint blocks with each point at the component radius from
zero. This is possible since the circle vectors start with
constant norm one and a private constant coordinate can raise
their norm to the diameter, which is at least one for these
grids. The finite reduction above includes zero as an extra
point to preserve these norms.
\end{namedproof}

\subsection{Why the exponent loses a second factor}
\label{sec:rank}

The two losses in the proof are linked. At low polynomial degree, accurate
phase matching forces the two lists to agree almost entirely,
up to sign. We first show that the corrections require many
independent polynomial directions. Those directions let us
test all excess atoms of one list at once. We allow nonpolynomial corrections.

\begin{statementblock}{Proposition}{rank}{Rigidity of phase matching}
Use $d$ blocks at level $r$, $R=dr$, $k=\binom mr^d$,
$\theta=q-2\downarrow0$, $\theta r\to\infty$ and $m/r\to\infty$.
Let $u_a$ be $n$ starting sign rows, normalized to unit length,
with repetitions allowed. For fixed $\beta<1/2$ and
$\eta>0$ suppose the associated polynomials satisfy
\[
 P_a=C_a+V_a,\qquad
 \max_a\|C_a\|_q\le e^{\beta\theta R},
 \qquad \Big\|\sum_a w_a V_a\Big\|_2\le e^{o(R)}|w|_2
                    \quad (w\in\mathbb R^n).
\]
Let $\mu$ give mass $1/n$ to each row and let $\nu$ be any
law on the unit sphere. Suppose their chord averages in (T10)
agree uniformly on $\mathbb R^k$ to within $e^{-\eta R}$.
There are constants $c,c'>0$ depending only on $\beta,\eta$
such that, for all sufficiently large indices, either
\[
       \log(m/r)\ge c/\theta
\]
or the two measures modulo sign have total variation distance
at most $e^{-c'R}$. For the full sign law only the first
alternative is possible.
\prooflink{rank}{Proof}
\end{statementblock}

The residual bound holds in our construction by (T1a),
orthogonality between levels and (T6). For direct comparison
of the two lists, (T4) rules out agreement up to sign.
Thus in either application $\log k\gtrsim R/\theta$.

\begin{namedproof}{Proposition}{rank}{Proof}
Suppose $\theta\log(m/r)<c$ for a sufficiently small fixed $c$.
Put $\delta=e^{-\eta R}$ and $L=e^{\eta R/40}$.

\paragraph{A cheap comparison requires low degrees in its residual.}
For one block put $P=P_{r,y}$ and $Z=y\cdot X/\sqrt m$.
Under $P^2\,d\gamma_m$, where $\gamma_m$ is standard Gaussian
measure, $Z^2\ge br$ has probability bounded below for every
fixed $0<b<4$. To see
this, translate the Gaussian and use orthogonality to get
\[
 \mathbb E P^2 e^{uZ-u^2/2}
 =\mathbb E P_{r,y}(X+uy/\sqrt m)^2
 =\sum_{l=0}^r\binom rl\binom{m-r+l}l (u^2/m)^l .
\]
Indeed after $l$ replacements each remaining monomial has
$\binom{m-r+l}l$ possible completions. Multiplying by $e^{u^2/2}$ and comparing coefficients of
$u^{2l}$ shows that the $l$th moment of $Z^2/r$ under this
measure tends to $\binom{2l}l$ for each fixed $l$. Only the
term of index $l$ survives after division by $r^l$.
Choose $l$ with $\binom{2l}l>b^l$ and apply Cauchy--Schwarz
on $Z^2\ge br$ using the bounded moment of order $2l$.

Choose $0<\lambda<1/8$ and $0<b<4$ with $\lambda b>\beta$.
In each block multiply $P$ by
\[
 W(Z)=\sum_{j=0}^{\lfloor\theta r\rfloor}
              \frac{(\lambda\theta Z^2)^j}{j!}.
\]
On the event above the term with $j=\lfloor\lambda b\theta r\rfloor$
alone is at least $\exp((\lambda b-o(1))\theta r)$ by Stirling.
For the product $Q_a$ of the modified blocks this gives
$\langle P_a,Q_a\rangle\ge e^{(\lambda b-o(1))\theta R}$.
Also
\[
 \|W\|_{2q/\theta}\le (1-4\lambda q)^{-\theta/(4q)}
 =e^{O(\theta)}
\]
for sufficiently small $\theta$. H\"older with $\|P\|_2=1$
gives $\|Q_a\|_{q/(q-1)}\le e^{O(\theta d)}$. Using instead
$\|P\|_q\le e^{O(\theta r)}$ gives $\|Q_a\|_2\le e^{O(\theta R)}$.
Thus $\langle V_a,Q_a\rangle\ge e^{(\lambda b-o(1))\theta R}$.

Identify coefficient space with the span of the orthonormal
starting monomials. For any subspace of dimension $h$, let $N$
count rows within $L^{-1/16}$ of the subspace, with repetitions.
In these rows replace the starting polynomial inside $Q_a$ by
the polynomial of its coefficient projection onto this subspace.
The error in second norm is at most $L^{-1/16}e^{O(\theta R)}$
by the same H\"older estimate. Indeed any degree $R$ polynomial
has $q$-norm at most $e^{O(\theta R)}$ times its second norm,
by interpolation between two and four. Since
$\|V_a\|_2\le e^{o(R)}$, the new pairing is still at least one.

Multiply the subspace by all polynomials of degree at most
$s=2d\lfloor\theta r\rfloor$ and take the span. It contains every
modified test, so each of the $N$ residuals projects onto it
with second norm at least $e^{-O(\theta R)}$. Sum the squared
norms and apply the adjoint residual bound on each orthonormal
basis element. This gives
\[
 Ne^{-O(\theta R)}\le h\binom{md+s}s e^{o(R)}.
\]
Since $\log\binom{md+s}s\le 2\theta R\log(e(1+m/(2\theta r)))
\le(2c+o(1))R$, we have $N\le h\sqrt L$ by choosing $c$ small.

\paragraph{Detecting a single frequency.}
Let $F_n(z)$ be the average of $\cos(\sqrt k\,u_a\cdot z)$,
and $F(z)$ the corresponding average under $\nu$. Then
$\|F_n-F\|_\infty\le 2\delta$. Indeed in the cosine series
of $|e^{ix}-1|^q$ the first nonconstant coefficient tends
to $-2$, and the absolute sum of the higher coefficients
tends to zero. The second derivatives are uniformly bounded
near two by differentiating $2^q|\sin(x/2)|^q$, giving a
summable bound $O(j^{-2})$. Apply (T10) with the stated
tolerance and bound the higher frequencies by the same
supremum at integer multiples of $z$.

\paragraph{Testing all excess atoms at once.}
Project by $\Pi$ onto the eigenspaces of $\sum_a u_a u_a^\top$
of eigenvalue at most $L$. Write $w_a=\Pi u_a$ and
$S=\sum_a w_a w_a^\top$. The complement has dimension at most
$n/L$ by the trace. Thus at most $n/\sqrt L$ rows have
$|w_a|\le L^{-1/16}$.

Take one index from each distinct pair $\{\pm u_a\}$ on which
$\mu$ has more mass than $\nu$ and $|w_a|>L^{-1/16}$. Call
the set of these indices $B$. We will detect the mass excess
on $B$ with a bounded test. Let $G,G'$ be independent standard
Gaussian vectors, $\sigma=L^{-2}$ and $T>0$. Given $G$, draw
independent $\xi_a$, independent of $G'$, with densities relative
to the standard one-dimensional Gaussian
\[
 1+{\bf1}_{a\in B}h(x)\cos(T\langle u_a,G\rangle),\qquad
 h(x)=\tfrac14(\cos(2x)-4e^{-3/2}\cos x+3e^{-2}).
\]
These integrate to one and $|h|\le1$. For a standard Gaussian
$g$ we have
\[
 e^{t^2/2}\mathbb E[h(g)e^{itg}]
   =\tfrac14 e^{-2}(\cosh(2t)-4\cosh t+3)
   =c_0 t^4+O(|t|^6)
\]
with $c_0>0$. Evaluate the cosines at
\[
       \sqrt k\,z=TG+\sigma\sum_a \xi_a w_a
                         +(I-\sigma^2 S)^{1/2}G'.
\]
For unit $v$ put $b_a=\langle w_a,v\rangle$, so
$\sum b_a^2\le L$. Conditional on $G$ the characteristic
function at $v$ is $e^{iT\langle G,v\rangle-1/2}$ times
\[
 \prod_{a\in B}\left(1+c_0\sigma^4 b_a^4\cos(T\langle u_a,G\rangle)
                       +O(\sigma^6|b_a|^6)\right).
\]
Beyond the constant and the sum of fourth-order terms the
error is $O(\sigma^6 L+\sigma^8 L^2)$ uniformly, by $|b_a|\le1$.

Take real parts and average over $G$. As $T\to\infty$,
\[
 \mathbb E\cos(T\langle G,v\rangle)\cos(T\langle G,u_a\rangle)
           \longrightarrow \tfrac12 {\bf1}_{v=\pm u_a}
\]
by the Gaussian characteristic function. This limit may be
taken under either measure by bounded convergence with all
parameters except $T$ fixed. The constant term cancels.
Comparing the expectations, using the uniform cosine bound and
$|b_a|=|w_a|^2$ at $v=\pm u_a$, gives
\[
 \sum_{a\in B}|w_a|^8
     \big(\mu(\{\pm u_a\})-\nu(\{\pm u_a\})\big)
 \lesssim \delta/\sigma^4+\sigma^2L+\sigma^4L^2
 \lesssim L^{-3}.
\]
Each weight exceeds $L^{-1/2}$. The omitted positive excess
is at most $L^{-1/2}$ by the subspace estimate. This proves
the total variation bound.

Finally $n\le k\sqrt L$ by taking the whole coefficient space.
For the full sign law each projective atom has mass
$2^{-d(m-1)}$. Indeed ratios of two monomials differing in
one index recover all relative signs in each block, since
$1\le r<m$. Hence the mass on the empirical support is at most
$k\sqrt L\,2^{-d(m-1)}=o(1)$ by $m/r\to\infty$ and
$\log k\le R\log(em/r)$. This excludes the second alternative.
\end{namedproof}

\subsection{How far can the derivative test go?}

For the random lists we can drop the assumptions on corrections
altogether. We construct two operators whose restrictions agree
exactly. They undo sampling on a band of polynomial degrees,
then suppress the degrees near its edges. The width of the band
is set by the number of samples.

\begin{statementblock}{Proposition}{spectral}{A common linear restriction}
Let $R=dr\to\infty$ for positive integers $d,r$, with $m$ positions
per block for an integer $m\ge r$, and put
$D=md$, $k=\binom mr^d$, $S=\log(em/r)$. Suppose $S\le R$ and
$n\ge k e^{100R}$. Let $\Omega$ be the uniform sign cube in
$D$ variables. For $z\in\mathbb R^k$ write
\[
 f_z(y)=k^{-1/2}\sum_A z_A\prod_{i\in A}y_i ,
\]
where $A$ uses $r$ positions in each block. For each of two
lists of $n$ samples drawn independently and uniformly, let
$I_s z$ be the vector of sampled values. Use normalized counting
measure. For $q=2+\theta$, $0<\theta\le1/4$, with probability
tending to one there are linear maps
$U_s:\ell_q^n\to L_q(\Omega)$ such that
\[
 U_1 I_1 z=U_2 I_2 z=f_z,\qquad
 \|U_s\|\le C\exp\big(CR\min\{\theta,\theta^3 S^2\}\big)
           \le C\exp(C\theta^2\log n).
\]
\prooflink{spectral}{Proof}
\end{statementblock}

Indeed $\min\{\theta,\theta^3 S^2\}\le\theta^2 S$ and
$RS\le R+\log k$. For any random step $e$ such that
$\mathbb E|f_e(y)|^q$ is independent of $y$, the common output
has exactly the joint moment norm of either input. This includes
the Gaussian product steps by changing signs of the Gaussians.
Consequently a lower bound using (4) for all
linear maps and such a step cannot gain more than this factor.
In particular the order $\theta^2\log n$ in the logarithm
of $A/B$ is sharp for the random construction near two.
Indeed $\log n\asymp R/\theta$ there, and the events for the
upper and lower estimates hold simultaneously with probability
tending to one. This does not give an embedding of the two
tori. The common linear restriction need not descend to them.

\begin{namedproof}{Proposition}{spectral}{Proof}
\paragraph{An operator concentrated near degree $R$.}
Let $N$ multiply each Walsh character by its degree and
$H=\lceil R/S\rceil$. Use the space $V$ of degree at most
$R+H$ with orthogonal projection $P_V$. If $\theta R<1$,
take $T$ to be the orthogonal projection to degree $R$.
Otherwise set
\[
 a=16\theta S^2/R,\qquad T=P_V\exp(-a(N-R)^2).
\]
In both cases $T$ fixes each $f_z$. We prove the required
norm estimate for $T$ on $L_q$, hence also on $L_p$ for
$p=q/(q-1)$ by self-adjointness. A real polynomial of degree $j$
has fourth norm at most $3^{j/2}$ times its second norm.
Indeed for one sign the fourth moment of $u+\epsilon v$
is bounded by $(u^2+3v^2)^2$ for real scalars. Apply the
second norm triangle inequality and induct, decreasing the
degree by one for $v$. Interpolation of moments gives a
$q$-norm bound $3^{j\theta/q}\le e^{\theta j}$ times the
second norm. Thus $\|T\|_{q\to q}\le e^{2\theta R}$ since
$T$ is a contraction at two and $H\le R$. This suffices
when $\theta R<1$.

For the sharper bound, the complex noise operator
$\exp(-(\theta|t|+it)N)$ is contractive on $L_q$.
To see this on one sign with values $z,w\in\mathbb C$, put
\[
 B=(z-w)(\bar z|z|^\theta-\bar w|w|^\theta).
\]
Write $u=|z|\ge v=|w|$ after exchanging the values and let
$\phi$ be their angle. Then
\[
 \operatorname{Re} B\ge u^\theta[(u-v)^2+uv(1-\cos\phi)],
 \qquad
 |\operatorname{Im} B|
 \le \theta u^\theta\sqrt{uv}(u-v)|\sin\phi|
 \le \theta\operatorname{Re}B .
\]
Here $\sqrt{uv}\log(u/v)\le u-v$ by the hyperbolic sine
inequality, and zero entries follow by continuity. Along the
semigroup with parameter $s(\theta|t|+it)$, differentiation
of the $q$th moment gives $-q\operatorname{Re}((\theta|t|+it)B)/4$
at the current values, which is nonpositive. Apply this in
one variable at a time since the degree is additive.

In the Gaussian Fourier integral for $\exp(-a(N-R)^2)$ deform
the line to $\zeta=t-i\theta |t|$. This is valid on every
eigenvalue by Gaussian decay on the intervening sectors.
The noise estimate bounds the operator norm by
\[
 \frac{\sqrt{1+\theta^2}}{\sqrt{4\pi a}}
 \int_{\mathbb R}
 e^{-(1-\theta^2)t^2/(4a)+\theta R|t|}\,dt
 \le C e^{C a\theta^2 R^2}.
\]
The omitted degrees $R+jH<l\le R+(j+1)H$, $j\ge1$, cost
in total at most
\[
 \sum_{j\ge1}\exp(-16\theta R j^2+\theta R(j+2))\le C.
\]
For each group use the largest multiplier in second norm
and the degree estimate above. Here $\theta R\ge1$.
This proves the asserted estimate for $T$.

\paragraph{Two sampling bounds.}
Write $E:V\to\mathbb R^n$ for evaluation on one list,
$G=E^*E$ in the normalized second norms and $K=\dim V$.
We have $\log K\le(R+H)S\le RS+2R$ by the binomial sum
bound (if $R+H>D$, use $K=2^D$). Thus $K/n\le e^{-97R}$
and $\log K\le R^2+2R$.

With probability tending to one $\|G-I\|\le e^{-10R}$ on
second norms. Here is a direct trace bound. Each unnormalized
evaluation row $a_i$ consists of the $K$ character values.
Expand the expected trace of $(G-I)^b$ with $b=2R$ using
the independent centered matrices $a_i a_i^\top-I$.
Singleton sample labels vanish, leaving at most $b/2$ distinct
labels. A word with $v$ distinct labels contributes at most
$2^b K^{b-v+1}$ in absolute value before the factor $n^{-b}$.
Indeed after selecting identity factors the remaining word
of length $l$ on $w$ labels has expectation of its trace
at most $K^{l-w+1}$. For a nonempty word expand the cyclic
product of inner products of consecutive rows. Assign a
character to each edge. The incident characters at every
vertex must multiply to one. After the non-tree edge choices,
the spanning tree labels are forced by removing leaves.
The empty word has trace $K$, and $l-w\le b-v$.
Counting at most $b^b$ patterns with at most $n^v$ labelings
per pattern gives
\[
 \mathbb E\operatorname{tr}(G-I)^b
 \le K(2b)^b(K/n)^{b/2}.
\]
Markov's inequality gives the claim.

Also $\|Ef\|_p\le C\|f\|_p$ simultaneously on $V$ with
probability tending to one. Normalize $\|f\|_2=1$, so
$\|f\|_p\ge e^{-2\theta R}$ by duality and the degree
estimate. Clip $|x|^p$ at height $B^p$, $B=e^{20R}$.
On the Gram event the discarded empirical mean is bounded
by $2B^{p-2}\le 2 e^{-2p\theta R}$. The clipped function
has Lipschitz constant at most $2B$. The expected supremum
of the absolute empirical error of the clipped functions
over this unit sphere is at most $8B\sqrt{K/n}$.

For this last estimate subtract an independent empirical mean
inside the supremum by Jensen. Swap each pair independently
and split the resulting signed sums by the triangle inequality.
Removing absolute values by treating both signs separately
costs another factor two, adjoining the zero function.
For each independent sign one may replace a Lipschitz function
of its coefficient by the coefficient times the Lipschitz
constant in bounding the expected supremum. Indeed condition on
all other signs, take two maximizers for the two possible signs
and bound the difference of their transformed values by the
Lipschitz constant times the absolute difference. Order the two
maximizers accordingly in the linear supremum. After all
replacements the expected norm of the signed mean of the rows
is at most $\sqrt{K/n}$ by the second moment. This proves
the estimate. Markov's inequality gives uniform clipped error
at most $e^{-10R}$ with probability tending to one. Adding
the discarded part proves the sampling bound.

\paragraph{Exact equality on the common domain.}
On the two good events use $U=T G^{-1} E^*$.
Then $UEf_z=f_z$ identically. To bound the norm, test its
adjoint $E G^{-1}T$ on $L_p(\Omega)$. For $h\in V$,
\[
 \|G^{-1}h\|_p\le\|h\|_p+2e^{-10R}\|h\|_2
                 \le 2\|h\|_p
\]
by the degree estimate and duality. Apply the sampling bound
and the $L_p$ norm estimate for $T$. Both lists satisfy the
two events simultaneously with probability tending to one.
\end{namedproof}

\section{Changing one ambient norm}
\label{sec:near}

In the linear gluing problem, changing a norm even slightly
can destroy the bound of two. Keep one copy of $\ell_q^N$
unchanged. Allow the other norm to be within linear distortion
$1+\delta$ of $\ell_q^N$. Identify isometric linear subspaces
and again take distances through the identified space.

\begin{statementblock}{Theorem}{near}{Instability of linear gluing}
Fix $0<\delta\le1$. For $1\le q\le2$ the supremum of $c_q$
of these gluings is comparable to $N^{1/q-1/2}$ with constants
depending only on $\delta$. For every fixed $2<q<\infty$ it
is unbounded. In fact, for all large $d$ we can take
$\delta=1/d$, $\log N=O_q(d\log d)$ and still force
$c_q\ge\exp(c_q' d)$ with $c_q'>0$.
All lower bounds already hold on at most $\exp(O(N\log N))$
points for sufficiently large dimensions.
\prooflink{near}{Proof}
\end{statementblock}

The distinction from Theorem~\ref{thm:even} is essential.
For example at $q=1$ we pass from distortion at most two to
order $\sqrt N$ at every fixed positive allowance.
Li's subspaces~\cite[Theorem~1]{li} allow distortion three
on both sides.

\begin{namedproof}{Theorem}{near}{Proof}
For the upper bound when $q\le2$, project each side linearly
onto the common space with norm at most
$(1+\delta)N^{1/q-1/2}$. Indeed pass through $\ell_q^N$
and use Euclidean orthogonal projection and norm comparison.
Map a point to its projection in the first copy together with
its residual in a separate block for each side. Use the given
linear realizations in $\ell_q^N$ on the residual blocks,
scaled to be noncontracting. Passing through the projections
bounds the original distance by the sum of the three block
distances. Conversely the map has the desired Lipschitz
bound on each side, hence on the gluing by agreement.

\paragraph{From almost equal norms to an exact identification.}
Use normalized $\ell_q$ on $Y=\mathbb R^N$. Suppose injective
maps $I_s:\mathbb R^K\to Y$ give norms within a factor $R$
of each other, $R^2\le1+\delta$. Keep the first copy and
give the second the norm
\[
        \|y\|'=\inf_z\big(R\|y-I_2z\|_q+\|I_1z\|_q\big).
\]
This is a norm between $1/R$ and $R$ times the old norm
by the triangle inequality and the choice $z=0$.
At $I_2x$ it equals $\|I_1x\|_q$ by comparison and $z=x$.
The gluing itself sits in a normed space. Take the quotient of
the $\ell_1$ sum by the subspace of pairs $(I_1z,-I_2z)$.
The quotient distance is exactly the minimum through a common
point, and the original norms on the two sides are unchanged.

Here is the form of the finite mesh argument we will need.
Suppose both matrices have Euclidean operator norm at most
$2\sqrt N$ and inverse norm on their images at most $C\sqrt N$.
Let $e$ be a random vector of Euclidean length $\sqrt K$.
Assume that for any two linear maps $V_s:Y\to L_q$ in the
\emph{original} norms, of norm at most $D_0$ with
$V_1 I_1=V_2 I_2=T$, we have
\[
   (\mathbb E\|Te\|_q^q)^{1/q}\le \xi D_0,\qquad
   (\mathbb E\|I_1e\|_q^q)^{1/q}=a\ge c_0>0 .
\]
Then a finite subset as in the theorem forces distortion
$\gtrsim\min(N,a/\xi)$.

To verify this, repeat the net construction in
Section~\ref{sec:even} with radius $N^5$ and mesh $\eta=N^{-200}$.
Suppose a noncontracting embedding has constant $D\le N$.
In smoothing the rounded maps, take as coordinates the columns
of $I_s$ followed by an orthonormal basis of the orthogonal
complement. Use widths $h=N^{-10}$ and $\epsilon=N^{-30}$
in the two groups. The forward coordinate norm is at most
$2\sqrt N$ and the inverse norm is $O(\sqrt N)$. A unit
vector for the old normalized norm has Euclidean length
at most $N$, hence coordinate absolute sum $O(N^2)$ in
the new basis. Smoothing moves values by at most
$O(D(Nh+\sqrt N\epsilon+\eta))$. In the interior ball of
radius $N^4$, the second directional derivative is bounded
by $O(N^6 N^4/\epsilon^2)$ by differentiating the kernel
twice. The difference quotient at step $N^{-90}$ thus gives
derivative norm at most $RD+o(1)$.

At common points, averaging transversely first leaves a
discrepancy $O(D(\sqrt N\epsilon+\eta))$. Differentiating
the remaining common kernel costs $O(N^2/h)$ even after
composing with the first $K$ rows of the second inverse
coordinate map. As before, add this discrepancy of derivatives
to the second derivative map for exact agreement at $o(1)$
extra cost. Start uniformly in $[-N^2,N^2]^K$ and travel by
$e$. Enlarging by $\sqrt K$ in every coordinate multiplies
volume by at most $\exp(K^{3/2}/N^2)\le2$ for large $N$.
Both images remain in the interior by the forward norm bound.
Noncontraction before rounding and smoothing gives displacement
of moment norm at least $a-o(1)$ on the first side. Jensen
along the segments and translation into the enlarged box give
at most $2^{1/q}\xi(RD+o(1))$, proving the assertion.

\paragraph{Below two.}
Use the Gaussian matrices of Section~\ref{sec:1}, now with
$K=\lfloor c_\delta N\rfloor$ columns and $N$ rows. Take
$I_s=J_s$. In addition to the sparse estimate there we can
require, for both lists and all $z$,
\[
    (1-\varepsilon)m_q |z|\le\sqrt K\,\|I_s z\|_q
           \le(1+\varepsilon)m_q |z|,\qquad
    m_q=(\mathbb E|Z|^q)^{1/q},
\]
where $Z$ is standard Gaussian and $\varepsilon>0$ is small
enough that $R=(1+\varepsilon)/(1-\varepsilon)$ works above.
Indeed for a fixed unit vector the $q$th power is an average
of copies of $|Z|^q$ after scaling. The centered variables
have moment generating function at most $\exp(Ct^2)$ for
$|t|\le1/8$ by Taylor's formula and $|Z|^q\le1+Z^2$.
Thus at tolerance $\varepsilon/4$ in norm the failure
probability is at most $2\exp(-c\varepsilon^2 N)$, uniformly
in $q$. Take a Euclidean net of mesh $\varepsilon/16$ and
size at most $(1+32/\varepsilon)^K$. Choosing $c_\delta$
small, the bounds hold on the net. Extending the upper bound
first and then the lower gives the display since $m_q\ge
\sqrt{2/\pi}$. The row length bound of two and this lower
bound give the required Euclidean operator estimates.

Let $e$ be uniform on the sphere of radius $\sqrt K$, so
$a\gtrsim1$. At a scalar output coordinate of $V_s$ write
$b_s$ for its coefficient vector. The common functional has
coefficient vector $w=J_1^\top b_1=J_2^\top b_2$. The sparse
estimate gives
\[
 |w|\lesssim_\delta N^{-1/2}(\|b_1\|_1+\|b_2\|_1).
\]
Testing the $N$ coordinate vectors gives
$\int\|b_s\|_q^q\le D_0^q$ with the \emph{unnormalized}
coefficient norm, since each input coordinate vector has
norm $N^{-1/q}$. Also $\mathbb E|w\cdot e|^q\le|w|^q$
by the second moment. Integrating and using
$\|b_s\|_1\le N^{1-1/q}\|b_s\|_q$ gives
$\xi\lesssim_\delta N^{1/2-1/q}$. The mesh argument now
proves the lower bound. Bounded dimensions need only two points.

\paragraph{Above two.}
At even $q$ the exact polygon gluing already suffices, with
$N=(q-1)^d$. Otherwise we need lists of rows that agree on
unbounded powers of linear forms, in place of bounded chord
lengths. We now take tensor products of two fixed lists and test each
block in a sufficiently high odd degree.

Fix integers $l>q+3$ and odd $m>2l$. Use $n=k^l$ sign rows
per list, with entries $\pm1/\sqrt k$ after normalizing independent
uniform signs, and denote each row by $a_i$.
For both $J_s$ require
\[
 (1-1/k)P(z)\le\|J_s z\|_q^q\le(1+1/k)P(z),
 \qquad P(z)=k^{-q/2}\mathbb E_\sigma|\sigma\cdot z|^q
\]
for all $z$, with $\sigma$ a uniform sign vector.
On the unit sphere $P\ge k^{-q/2}$ by the second moment.
Both functions have Lipschitz constant at most $q$ there.
Use a net of mesh $k^{-1-q/2}/(4q)$, of log cardinality
$O_q(k\log k)$. Hoeffding at tolerance $k^{-1-q/2}/2$ has
exponent of order $k^{l-2-q}$, sufficient for the net.
Across both lists
distinct rows have inner product at most $C_l\sqrt{\log k/k}$
in absolute value with high probability by the sign tail bound.

Write $c=\mathbb E|Z|^q$. With $H_m$ normalized as before,
the derivative
at zero of $\mathbb E|Z+bH_m(Z)|^q$ is
\[
                \frac{qc}{\sqrt{m!}}
                \prod_{j=1}^{(m-1)/2}(q-2j).
\]
Indeed expanding the monic polynomial $\sqrt{m!}H_m$ and
using the Gaussian moment recursion gives a monic polynomial
in $q$ of degree $(m-1)/2$ after division by $qc/\sqrt{m!}$.
Orthogonality supplies the roots. Thus the derivative is
nonzero, the only place where we need the exclusion of even
integers. By strict convexity
and coercivity the minimizer $b$ is unique and nonzero.
Put $\psi(z)=z+bH_m(z)$, $c_*=\mathbb E|\psi(Z)|^q>0$.
For either list $J$ and a standard Gaussian $X\in\mathbb R^k$
define $v(X)_i=\psi(a_i\cdot X)$.

For a scalar linear functional $u$ let $w=J^\top u$. We have

\[
                 \mathbb E|u(v(X))|^q\ge c_* |w|^q.            \tag{5}
\]

Indeed for $w\ne0$ condition on $Z=\hat w\cdot X$, where
$\hat w=w/|w|$. The conditional mean is $|w|Z$ plus a
multiple of $H_m(Z)$, by the conditional expectation identity
for Hermite polynomials. This identity follows by conditioning
the generating function $\exp(tZ-t^2/2)$ for a correlated
standard Gaussian on the other variable. Jensen gives (5).

Normalize $u$ so that $\mathbb E|u(v(X))|^q=c_*$.
If $w\ne0$, the midpoint of $u(v(X))$ and
$|w|\psi(\hat w\cdot X)$ has the same lower bound (5)
by conditioning. Apply the scalar inequality
$|(a+b)/2|^q+|(a-b)/2|^q\le(|a|^q+|b|^q)/2$ to get
\[
 \|u(v(X))-|w|\psi(\hat w\cdot X)\|_{L_q}
 \le 2(c_*(1-|w|^q)/2)^{1/q}.
\]
The linear parts cancel. For unit $a,a'$ the inner product
of $H_m(a\cdot X)$ and $H_m(a'\cdot X)$ equals $(a\cdot a')^m$
by the same generating function. Taking the second norm gives
\[
 \operatorname{dist}\big(\hat w^{\otimes m},
       \operatorname{span}\{a_i^{\otimes m}\}_i\big)
 \le \frac{2(c_*(1-|w|^q)/2)^{1/q}}{|w|\,|b|}.             \tag{6}
\]
The combined Gram matrix of these row powers differs from
the identity in operator norm by at most
$2n(C_l\sqrt{\log k/k})^m=o(1)$ by the absolute row sums.
The two spans therefore have mutual inner products $o(1)$
on their unit balls.

\paragraph{A gap independent of the dimension}

For each list allow probability mixtures of the functions
$|w\cdot X|^q/c$ with $\mathbb E|u(v(X))|^q=c_*$.
Call the two resulting functions $A,B$. A third function has
the form $H=|LX|^q/c$, where $L$ maps to a Euclidean space
and has squared Hilbert--Schmidt norm one. All have integrals
at most one. For $H$, diagonalize $L^\top L$ and apply
convexity of $t^{q/2}$ to a weighted sum of squares.
We claim that for all sufficiently large $k$,
\[
                 \mathbb E(ABH)^{1/3}\le \rho<1.             \tag{7}
\]
Otherwise take a sequence with left side tending to one.
Each mean tends to one by H\"older. The same applies to
$\mathbb E\sqrt{AH}$ by writing the integrand as
$(\sqrt{AH})^{2/3}B^{1/3}$. Thus for any unit vector $z$,
\[
           |\mathbb E (A-H)(z\cdot X)^2|=o(1),
\]
and likewise for $B$. Factor $A-H$ into a difference and a
sum of square roots. The difference tends to zero in second
norm. The sum multiplied by the Gaussian square has bounded
second norm by Cauchy--Schwarz, since the profiles have
bounded second norms by convexity and Gaussian moments.

Let $\lambda$ be the largest eigenvalue of $L^\top L$,
with unit eigenvector $z$. Then $\lambda\to1$. Indeed
if $\lambda\le1-\delta$ for a fixed $0<\delta\le1/2$,
the eigenvalues are a convex combination of permutations
of $(1-\delta,\delta,0,\ldots)$. In the simplex capped
at $1-\delta$ any two interior entries can exchange mass
until one reaches a boundary. Convexity therefore bounds
$\mathbb E H$ by the normalized two-weight moment, strictly
below one by strict convexity on two independent squares.

Now $\mathbb E H(z\cdot X)^2\ge\lambda^{q/2}(1+q)$.
A summand of $A$ or $B$ contributes the weighted moment
\[
 \mathbb E |w\cdot X|^q (z\cdot X)^2/c
           =|w|^q(1+q\langle\hat w,z\rangle^2)
\]
by resolving $z$ along $\hat w$ and using the Gaussian moment
recursion. Count the contribution as zero for $w=0$. Thus
in each mixture the nonnegative deficits
\[
  1-|w|^q,\qquad 1+q-|w|^q(1+q\langle\hat w,z\rangle^2)
\]
both tend to zero in mean. Select one summand in each
mixture with both deficits tending to zero. Its $\hat w$
approaches $z$ up to sign, and (6) places $z^{\otimes m}$
at distance $o(1)$ from each span because $m$ and $b\ne0$
are fixed. This contradicts the Gram bound and proves (7).

\paragraph{Testing two linear maps without exact agreement}

Let $K=k^d$, $N=n^d$, and $I_s=J_s^{\otimes d}$ for the
two lists $s=1,2$. Use normalized $\ell_q$ on $\mathbb R^N$.
Let $U_s:\mathbb R^N\to L_q$ be linear of norm at most $D_0$,
and put $T_s=U_s I_s$. Use independent standard Gaussian
vectors $X_j\in\mathbb R^k$ and $e=X_1\otimes\cdots\otimes X_d$.
Writing the target measure as $\mu$, we claim

\[
 \mathbb E\int |T_1 e|^{2q/3}|T_2 e|^{q/3}\,d\mu
        \le c^d \rho^d D_0^q.                                \tag{8}
\]

At each output coordinate let $u_s$ be the corresponding
scalar functional of $U_s$. After $j$ slots are fixed, contract
its first $j$ slots with $J_s X_i$ and call the residual
functional $u_{s,j}$. Contract the coefficient tensor of $T_1$
at the same output coordinate with the first $j$ vectors $X_i$,
calling the result $t_j$. Use the three costs

\[
 A_{s,j}=\frac{
 \mathbb E |u_{s,j}(v_s(X_{j+1})\otimes\cdots\otimes v_s(X_d))|^q}
 {c^j c_*^{d-j}},
 \qquad H_j=|t_j|^q/c^j ,
\]

where the expectation averages only the remaining slots.
For each prefix the ratios of the next costs to the present
ones are exactly of the form in (7). For $A_{s,j}$ freeze
the variables after $j+1$ and mix using the individual
denominator contributions as weights. For $H_j$ unfold the
first remaining tensor index as the input index of $L$.
Zero denominators imply vanishing next costs by (5) and
linearity. Thus integrating the geometric mean costs a factor
$\rho$ per slot. At the end the first-list output occurs
twice and the second once. Initially each $A_{s,0}$ integrates
to at most $D_0^q$ by the coordinate moments $c_*$.
The initial $H_0$ integrates to at most $D_0^q$ by testing
$T_1$ on a standard Gaussian in all $K$ coordinates and using
the unit lengths of the rows of $I_1$. H\"older over the target
proves (8). This argument applies to arbitrary linear maps and
requires no factorization of their coefficient tensors.

Take $k=4d^2$, $K=k^d$, $N=n^d$ and $I_s=J_s^{\otimes d}$.
Replacing one list at a time by the full sign distribution,
conditional on the remaining rows, compares the $q$th power
of each norm with the full product average within the factors
$(1\pm1/k)^d$. Hence we can take
\[
          R=\left(\frac{1+1/k}{1-1/k}\right)^{d/q},
          \qquad R^2\le1+1/d
\]
for all large $d$. Unit rows give the forward Euclidean bound
and the full sign second moment gives
$\|I_s z\|_q\ge |z|/(2\sqrt K)$, sufficient for the inverse.
In (8) take $e$ to be a product of independent uniform
sphere vectors of radius $\sqrt k$. Independent radial
moments divide out, replacing $c$ by the $q$th absolute
moment $c_k\ge1$ of a sphere coordinate. Thus $a^q=c_k^d$
by the unit rows. For equal restrictions (8) gives
$\xi=a\rho^{d/q}$. The mesh argument proves the theorem.
\end{namedproof}

\subsection{How far apart must the restrictions remain?}

Gluing would force exact agreement. We can also measure the
least disagreement possible when the maps on both sides
are free to change. Li~\cite[Theorems~1 and~2]{orbit}
obtains sharp orbit distances under surjective linear
isometries of $L_q[0,1]$, including examples with exponentially
small errors in the domain dimension. We allow both ambient
maps to be nonlinear with growing distortion and measure
the difference of the restrictions in Lipschitz norm.

\begin{statementblock}{Theorem}{separation}{Nonlinear changes of both copies}
Fix $2<q<\infty$. There exist normed spaces $E_d$ and linear
maps $I_s:E_d\to\ell_q^N$ with $I_1$ isometric and $I_2$
changing norms by factors in $[1-O_q(1/d),1+O_q(1/d)]$.
At even $q$ both are isometric. There is $\gamma_q>0$ such
that for any noncontracting maps $U_s:\ell_q^N\to L_q$ into
one space with Lipschitz constants at most $\exp(\gamma_q d)$,
\[
             \operatorname{Lip}(U_1I_1-U_2I_2)
                                  \ge 2^{1/q}-o(1).
\]
The limit is sharp by placing the copies in disjoint blocks.
\prooflink{separation}{Proof}
\end{statementblock}

\begin{namedproof}{Theorem}{separation}{Proof}
Use the preceding lists, or the two polygons at even $q$.
Give the common parameter space $E_d$ the norm $\|I_1z\|_q$.
Use the sphere product $e$ above or the product of unit circle
directions in the polygon case. Write $a^q=\mathbb E\|I_s e\|_q^q$,
the same for both lists. For linear maps $V_s$ of norm at
most $D=\exp(\gamma_q d)$ put $A_s=V_s I_s$.
Even without agreement, we have
\[
 \mathbb E\int |A_1e|^{2q/3}|A_2e|^{q/3}\,d\mu
           \le a^q\rho^d D^q.
\]
This is (8). For the polygons use the proof of (3) with
the coefficient norm $H_j$ taken throughout from $A_1$.
The restrictions need never coincide in the ratio estimates.
At the last step the first output occurs twice and the
second once, giving the displayed powers.

Each pure $q$th moment is at most $a^qD^q$. H\"older gives
both mixed moments with exponents $(q-1,1)$ and $(1,q-1)$
at most $a^q D^q\rho^{3d/(2q)}=o(a^q)$ if
$\gamma_q<-3\log(\rho)/(2q^2)$. Use weight $3/(2q)$ on the
displayed estimate and distribute the rest on the pure
powers. The scalar inequality
\[
 |u-v|^q\ge |u|^q+|v|^q-C_q(|u|^{q-1}|v|+|u||v|^{q-1})
\]
therefore gives
\[
 \mathbb E\|(A_1-A_2)e\|_q^q
   \ge \sum_s\mathbb E\|A_s e\|_q^q-o(a^q).                  \tag{9}
\]

For nonlinear $U_s$, first smooth each in its entire ambient
space at width $\epsilon$. Then smooth along the two copies
of $E_d$ using the same smooth probability kernel at width
$h$. Use compactly supported kernels. The maps still have
Lipschitz constants at most $D$. Apply (9) to their
derivatives along $E_d$. For fixed $d,h$, as $\epsilon\to0$
the restrictions and these derivatives converge uniformly to
those of $g_s=(U_s I_s)*\varphi_h$ since the ambient smoothing
error is $O_d(D\epsilon)$ and differentiating the common
kernel costs $O_d(1/h)$. Hence (9) holds at every point for
$A_s=Dg_s$ with the same error. Its left side is at most
$a^q\operatorname{Lip}(U_1I_1-U_2I_2)^q$ by the shared kernel.

Average over $[-R,R]^K$, where $K=\dim E_d$, and let
$b=|e|$ be the fixed Euclidean step length. Segments starting
in the box of radius $R-b$ stay inside the original box
for $R>b$. Jensen along the segments and translation give
for each averaged pure moment a lower bound
\[
             (1-b/R)^K
        \mathbb E[(\|I_s e\|_q-O_d(Dh))_+^q].
\]
Here we used noncontraction before tangential smoothing.
Let $R\to\infty$ and then $h\downarrow0$ at fixed $d$.
The two terms contribute at least $2a^q$, proving the claim.
\end{namedproof}

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the arguments, compared them with earlier results and wrote
the exposition. A separate AI reader checked the arguments
in this version. Independent human review and formal
verification are pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}